\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array}
\usepackage[expansion=false]{microtype}
\usepackage[letterpaper,textwidth=6.18in,textheight=8.92in,centering,headsep=15pt]{geometry}
\usepackage{tikz}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Tangent spaces and logarithmic jets in the proof of Schanuel's conjecture},pdfauthor={Kai Cheung},
 pdfsubject={Transcendence theory and formal verification},
 pdfkeywords={Schanuel's conjecture, logarithmic jets, algebraic independence, Lean},
 bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{inputthm}[theorem]{Arithmetic input}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\Gm}{\mathbb G_{\mathrm m}}
\newcommand{\Ga}{\mathbb G_{\mathrm a}}
\newcommand{\OO}{\mathcal O}
\newcommand{\mm}{\mathfrak m}
\newcommand{\LL}{\mathcal L}
\newcommand{\kb}{\overline{\mathbb Q}}
\newcommand{\LLt}{\widetilde{\mathcal L}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\Lie}{\operatorname{Lie}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\PP}{\mathcal P}
\newcommand{\II}{\mathcal I}
\newcommand{\code}[1]{{\small\texttt{#1}}}
\newcommand{\pin}{0a7d702ba75db81ba09de7600adeefcd637588c1}
\newcommand{\releasecommit}{b0209f369c3fc1794a4a3cd4a238a5ceff9a2df3}
\newcommand{\releasefile}[2]{\href{https://github.com/tech-esg-i/schanuel/blob/\releasecommit/#1}{#2}}
\newcommand{\repo}{https://github.com/openai/math/tree/\pin}
\newcommand{\ofile}[2]{\href{https://github.com/openai/math/blob/\pin/lean/OAI/NumberTheory/Transcendence/#1.lean}{#2}}
\title[Two reductions for Schanuel's conjecture]{Tangent spaces and logarithmic jets in the proof of Schanuel's conjecture}
\makeatletter
\renewcommand{\@setauthors}{%
  \par\addvspace{10pt}\begingroup\centering
  \normalsize\href{https://orcid.org/0009-0006-1285-2210}{\authors}\par
  \vspace{2pt}\small
  \def\author##1{}%
  \def\address##1##2{##2\enspace\textperiodcentered\enspace}%
  \def\email##1##2{\href{mailto:##2}{\texttt{##2}}}%
  \addresses\par\endgroup\addvspace{8pt}}
\renewcommand{\@setaddresses}{}
\makeatother
\author{Kai Cheung}
\address{ESG-i Research}
\email{kai.cheung@esg-i.com}
\date{December 18, 2026}
\begin{document}
\begin{abstract}
We give two reductions in OpenAI's proof of Schanuel's conjecture. In the analytic argument, a failure of tangency forces the mean vanishing order at truncation $Ld$ to be at least $Ld-L^h$, where $h$ is the dimension of the subgroup. Keeping its Lie algebra fixed along a sheet lets us apply a projected residue argument using only first derivatives. In the arithmetic argument, integer division replaces the matching step in the comparison of moment evaluations. A transverse polynomial count then bounds the missing dimension of a single jet. At fixed measurement rate $\delta>0$, we can take the ratio $m/d$ of jet order to polynomial degree to be any integer at least $4/\delta$, independently of the ambient dimension. The degree still depends on the dimension. The accompanying Lean formalization checks three versions of the arithmetic deduction using OpenAI's inputs. We also separate consequences of independence of logarithms from applications of the full transcendence degree bound.
\end{abstract}
\maketitle

\section{Introduction}
The numbers $2^\pi$ and $2^{\log 3}$ illustrate two different questions. Can a nontrivial product of integer powers of them be algebraic? Can a nonzero polynomial with algebraic coefficients vanish on the pair? The answer to both questions is no. For the first, algebraic independence of logarithms suffices. For the second we use the full Schanuel bound. The difference between these arguments helps locate the arithmetic work in the proof.

Let $k=\kb\subset\C$. All logarithms of positive real numbers in examples are real. For other complex numbers a logarithm means any specified value. Write $d$ for the universal derivation of $\C/\Q$ and put
\[
                 w(u)=du-\frac{d(\exp u)}{\exp u}.
\]
A field derivation need not satisfy the analytic chain rule for the exponential. The form $w(u)$ records precisely that difference.

\begin{theorem}[OpenAI {\cite[Theorems 1.1 and 1.5]{SC}}]\label{th:sc}
For every finite tuple $u=(u_i)$ of complex numbers,
\begin{equation}\label{eq:sc}
 \trdeg_{\Q}\Q(u,\exp u)\ \ge \dim_{\C}\Span_{\C}\{w(u_i)\}
 \ =\ \dim_{\Q}\Span_{\Q}\{u_i\}.
\end{equation}
Here $\exp u$ is taken coordinatewise.
\end{theorem}

Schanuel's conjecture, recorded by Lang \cite[pp.~30--31]{Lang}, is the inequality between the outer terms. Ax's differential theorem \cite{Ax} concerns an exponential equation in a differential field. Passing from functions to prescribed complex values requires additional information. OpenAI obtains this information by arithmetic comparison of periods \cite{Periods,SC}.

We ask how much local geometry suffices to rule out a counterexample and how many polynomial conditions are needed in the arithmetic argument.

\subsection*{The reduction}
In the moving case of \cite{SC} a local map $\Phi$ records the discrepancy between an argument and a logarithm of its proposed exponential. There are small analytic sheets $S$ approaching the original point. Each sheet gives an algebraic subgroup $H$ of an affine group. In coordinates centred at $p\in S$, the sheet maps into $H$. The question is how much of $H$ must lie in the image of the ambient variety $W$.

The proof in \cite[\S\S5--7]{SC} obtains inclusion of the whole germ of $H$ and transfers an existence assertion to the original point. We prove that the weaker conclusion
\begin{equation}\label{eq:tangent-intro}
              \Lie H\subseteq d(\Phi_p)_p(T_pW)\qquad(p\in S)
\end{equation}
suffices. Here $H$ may change \emph{between} sheets but is constant \emph{along} each sheet. We retain the latter information by taking the Zariski closure of the family of pairs. The resulting argument adapts the constant-plane condition in OpenAI's Lean development \cite{Lean}, specifically
\ofile{Schanuel/Counterexample}{\code{Schanuel.Counterexample.ax}}, to the analytic sheets of the written proof.

The proof uses \cite[Proposition~3.2, \S4, \S5.1 and Proposition~6.1]{SC}. We state the required inputs, including the order of quantifiers, in Sections~\ref{sec:min} and~\ref{sec:sheet}. We bypass the uniform contact lemma and the assertion about subgroup germs in \cite[Lemma~5.1 and Proposition~2.1]{SC}. The arithmetic approximation and simultaneous comparison of periods remain essential inputs to this argument. This deduction ends in Section~\ref{sec:transfer}.

\subsection*{Two ways to use the same obstruction}
For a rationally independent tuple with dependent forms, minimality makes the image of the discrepancy map a hyperplane $A$. Consider a plane $U$ whose basis is fixed by a derivation moving a prescribed exponential and whose span contains its discrepancy vector. The projected residue in Section~\ref{sec:min} forces $A+U$ to be the entire space. The two arguments use this fact in opposite directions.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
 font=\small, x=1cm, y=1cm,
 base/.style={draw=black!55,rounded corners=2pt,inner sep=5pt,align=center,text width=6.62cm,minimum height=1.18cm},
 given/.style={base,fill=black!7},
 common/.style={base,text width=11.2cm,draw=black!85},
 conn/.style={-latex,line width=.6pt,draw=black!80}]
\node[common] (a) at (0,0) {\textbf{A minimal failure with a moving endpoint}\\
OpenAI's logarithm theorem rules out algebraic endpoints.\\
A projected residue forces $A+U$ to be the full space (\S\ref{sec:min}).};
\node[given] (b) at (-3.65,-1.98) {\textbf{Analytic input from \cite{SC}}\\
Fine sheets and the upper bound\\
$\mu_p(d,n)\le B_0 d$ (\S\ref{sec:sheet})};
\node[given] (c) at (3.65,-1.98) {\textbf{Arithmetic inputs from \cite{Lean}}\\
Packets with a common pivot set and\\
simultaneous measurements (\S\ref{sec:packet})};
\node[base] (d) at (-3.65,-3.87) {\textbf{Count local monomials}\\
Failure of tangency costs a dimension.\\
The mean is at least $Ld-L^h$.};
\node[base] (e) at (3.65,-3.87) {\textbf{Pack scalar evaluations}\\
Division and a one-sided bound give\\
$r\ell(\mathrm{scalar})\le\ell(\mathrm{vector})$ (\S\ref{sec:division}).};
\node[base] (f) at (-3.65,-5.76) {\textbf{Keep the plane fixed}\\
Tangency and incidence give $U\subseteq A$,\\
contradicting $A+U$ full (\S\ref{sec:transfer}).};
\node[base] (g) at (3.65,-5.76) {\textbf{Use transversality}\\
Count jets, then prove the strict reverse\\
length inequality (\S\S\ref{sec:auxiliary}--\ref{sec:graded}).};
\node[common,minimum height=0.9cm] (h) at (0,-7.4) {\textbf{No minimal failure.} Differential independence gives \eqref{eq:sc}.};
\draw[conn] (a.south -| b.north) -- (b.north);
\draw[conn] (a.south -| c.north) -- (c.north);
\draw[conn] (b)--(d);\draw[conn] (c)--(e);
\draw[conn] (d)--(f);\draw[conn] (e)--(g);
\draw[conn] (f.south)--(f.south |- h.north);
\draw[conn] (g.south)--(g.south |- h.north);
\end{tikzpicture}
\caption{Two deductions from cited arithmetic results. The left column uses the upper bound proved in OpenAI's written paper. The right column works with the measurement theory of the Lean development. The two jet spaces need not be identified.}\label{fig:routes}
\end{figure}

In Figure~\ref{fig:routes}, geometry produces a forbidden inclusion on the left. On the right, the residue calculation supplies transversality, which makes the vector measurement too small. The paper and the accompanying Lean sources \cite{Cheung} give three ways to finish the right column. They share the same estimates for approximation and simultaneous measurement.

\subsection*{The numerical gain}
Write $r=\binom{d+q}{q}$ for the dimension of the polynomial space of degree at most $d$ on a $q$-plane in $N$ variables. Let $C$ be the codimension of the moment functionals on the plane whose pullbacks belong to the jet of order $m$. The flat comparison of Section~\ref{sec:graded} needs only
\[
                         2dr<\delta mC .
\]
The essential point is to make $C$ a fixed fraction of $r$ even when $N$ grows. For an auxiliary degree $e_0\le d$, Proposition~\ref{prop:aux} bounds $C$ below by $\binom{d-e_0+q}{q}$ under an explicit dimension inequality. Taking $d=2Ne_0$ with $e_0$ as in Corollary~\ref{cor:aux} gives $C>r/2$. Consequently the single choice $m=Md$ with $\delta M\ge4$ works for all $q\le N$. Table~\ref{tab:indices} compares the resulting degrees and orders. Appendix~\ref{sec:lean} identifies the formal results for each choice.

\subsection*{Reading the applications}
Write $\LL=\{v\in\C:\exp v\in k^\times\}$ and $F=k(\LL)$. Table~\ref{tab:levels} lists sufficient hypotheses for the proofs given here. It makes no assertion that a weaker hypothesis could never suffice.

\begin{table}[ht]
\caption{Arithmetic inputs to the applications.}\label{tab:levels}
\centering\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.32\linewidth}@{\hspace{1.6em}}>{\raggedright\arraybackslash}p{.635\linewidth}@{}}
\toprule
Input & Representative deductions \\
\midrule
Logarithm theorem (Theorem~\ref{th:logs})
 & Independence of prime logarithms with $\pi$, three, four and five exponentials, transcendence of $2^\pi$, logarithm matrices and consecutive colossally abundant numbers.\\[4pt]
Logarithm theorem and Arithmetic input~\ref{in:exp} on $e^\beta$ over $F$
 & Independence of the pairs $(e,\pi)$ and $(e+\pi,e\pi)$. Transcendence of $e^e$, $2^e$ and nontrivial products of their integer powers.\\[4pt]
The full bound \eqref{eq:sc}
 & Joint independence in families, the Gel'fond--Schneider independence problems and Ribenboim's seventeen numbers.\\
\bottomrule
\end{tabular}
\end{table}

The deductions in the first two rows bypass the moving sheets and their mean jet estimate. They are elementary consequences of deep theorems. Many implications predate the proofs of their hypotheses. The references below identify the classical formulations and earlier deductions. Sections~\ref{sec:log}--\ref{sec:full} can be read independently of the arithmetic refinements.

\section{A minimal tuple and a projected residue}\label{sec:min}
\subsection{Algebraic endpoints}
The set $\LL$ is a $\Q$-vector space. Indeed, exponentiating a rational multiple gives a root of an integral power of an algebraic number. Put $\tau=2\pi i$.

\begin{theorem}[Independence of logarithms, OpenAI]\label{th:logs}
Any $\Q$-linearly independent finite family in $\LL$ is algebraically independent over $k$.
\end{theorem}
\begin{proof}
Use the algebraic-endpoint result \cite[Proposition~3.2]{SC}, which proves this when the list starts with $\tau$. For a given family, enlarge its rational span by $\tau$ and take a basis starting with $\tau$. All exponentials of the basis are algebraic. The original family is obtained from this algebraically independent basis by a rational matrix of full row rank. Complete the transformation to an invertible matrix to see that independence persists.
\end{proof}
The cited proposition uses the Kummer image and the fixed line test of \cite[Corollary~7.2]{Periods}. Its proof does not use Theorem~\ref{th:sc}. This order of dependence matters in the applications.

\subsection{Minimality}
We use the minimality and rational projection argument of \cite[\S2]{SC}. The product rule makes $w$ additive, hence $\Q$-linear. Suppose an independent family has dependent forms. Adjoining $\tau$ and taking a rational basis preserves the positive rank deficit. Choose such a basis of minimal length $N$ among failures containing $\tau$ as first entry. Write
\[
 z=(\tau,z_1,\ldots,z_s),\qquad y_i=\exp z_i,\quad y_0=1,
 \qquad s=N-1,\qquad K=k(z,y).
\]
If all $y_i$ are algebraic, $w(z_i)=dz_i$, and Theorem~\ref{th:logs} implies their independence. Here and below one may extend a transcendence basis and then extend derivations across a separable algebraic extension. Thus $s\ge1$ and we may assume that $y_1$ is transcendental.

For a field $E\supset K$ define
\[
 \Delta_E(D)=(Dz_i-Dy_i/y_i)_{0\le i\le s},\qquad
 A_E=\im\big(\Delta_E:\Der_{\Q}(E,E)\longrightarrow E^N\big).
\]
We have $A_E=E\otimes_K A_K$ inside $E^N$. A derivation of $E$ restricts to an $E$-valued derivation of $K$, and all these restrictions occur by the extension property just recalled. In particular the rank of the forms at our complex tuple is $\dim_K A_K$.

\begin{lemma}\label{lem:excluded}
For every such $E$, the space $A_E$ is a hyperplane containing no vector $(0,m)$ with $0\ne m\in\Q^s$.
\end{lemma}
\begin{proof}
Over $\C$, fix such an $m$ and project along its line by retaining the first coordinate and taking $s-1$ independent integral rows annihilating $m$ in the remaining coordinates. The projected tuple is rationally independent and starts with $\tau$. By minimality its forms have rank $N-1$. The proper space $A_{\C}$ therefore has dimension $N-1$ and intersects the kernel trivially. The ranks of the defining matrices and of their augmentations by a rational column are unchanged by field extension from $K$.
\end{proof}

\subsection{Descent by a single linear projection}
There is a useful way of transporting the preceding obstruction when the field in which we find a derivation is larger than the field in which we must count dimensions. It also explains why we place no algebraicity condition on the extension in Lemma~\ref{lem:res}.

\begin{lemma}[Descent of a spanning assertion]\label{lem:descend}
Let $K\subseteq E$ be any field extension of characteristic zero, let $z\in K^N$ and $y\in(K^\times)^N$, and let $v_1,\ldots,v_a\in K^N$. Then
\[
 A_E+\sum_j E v_j=E^N\quad\Longleftrightarrow\quad
 A_K+\sum_j K v_j=K^N.
\]
\end{lemma}
\begin{proof}
For descent, extend $1$ to a $K$-basis of $E$ and let $r:E\to K$ take its coefficient. Given $w\in K^N$, write $w=\Delta_E(D)+\sum_j c_jv_j$. Since $r$ is $K$-linear, $D_0=r\circ D|_K$ obeys the product rule on $K$. In particular
\[
 r(Dy_i/y_i)=D_0y_i/y_i,\qquad
 w=\Delta_K(D_0)+\sum_j r(c_j)v_j.
\]
For ascent, express each coordinate vector using the right side and extend its derivation to $E$ by a transcendence basis and separability. The coordinate vectors span $E^N$.
\end{proof}

The same projection acts on the derivation and the coefficients of the columns. It need not preserve products of arbitrary elements of $E$. In particular, a derivation on $E$ need not preserve $K$. The argument works because the columns have entries in $K$. Section~\ref{sec:packet} applies it after the plane has been defined over the smaller field.

\subsection{A constant plane}
The following form of the residue argument uses only a one-variable field trace. Compare \cite[\S2]{SC}, the separation of logarithmic and exact differentials in \cite[Proposition~4]{Rosenlicht} and the constant-plane condition in \cite{Lean}.

\begin{lemma}[Projected residue]\label{lem:res}
Let $E$ be a field of characteristic zero, $z\in E^N$, $y\in(E^\times)^N$, $y_0=1$, and $D\in\Der_{\Q}(E,E)$. Let $U\subset E^N$ have a basis with entries in $c=\ker D$. If $\Delta_E(D)\in U$ and $Dy_j\ne0$, then $A_E+U$ contains a vector $a\in\Z^N$ with $a_0=0$ and $a_j\ne0$.
\end{lemma}
\begin{proof}
Choose a matrix $P$ over $c$ with kernel $U$ after extension of scalars. The coordinates $\alpha_i$ of $P(dz-dy/y)$ in $\Omega^1_{E/c}$ are closed and vanish on $D$. The Lie derivative along $D$ kills each of them by Cartan's formula. Explicitly it sends $f\,dg$ to $D(f)\,dg+f\,d(Dg)$, and on this column of forms the result is $d(P\Delta_E(D))=0$.

Select a maximal $E$-independent subfamily. Express every remaining form in this basis. Applying the Lie derivative to the expressions shows that every coefficient is in $c$. Thus the space of relations is generated over $E$ by relations with coefficients in $c$.

Since $Dy_j\ne0$, separability makes $y_j$ transcendental over $c$. Extend it to a transcendence basis and let $B$ be the field generated by the other basis elements over $c$. Inside $E$ take a finite extension $E_0/B(y_j)$ containing the coordinates $z_i,y_i$. The constant relations above descend to $\Omega^1_{E_0/B}$ by passage to relative differentials and injectivity after separable extension. Trace to $B(y_j)$, then take the residue at $y_j=0$. The trace of an exact differential is exact, and that of $dy_i/y_i$ is the logarithmic differential of the norm. Both identities follow by summing the conjugate forms. Consequently the same constant relations hold among the entries of $Pa$, where
\[
       a_i=-\operatorname{ord}_{y_j=0}
                 \operatorname{Norm}_{E_0/B(y_j)}(y_i).
\]
In particular $a_0=0$ and $a_j=-[E_0:B(y_j)]$. Sending $\alpha_i$ to $(Pa)_i$ defines a linear functional on their span, since all relations are respected. Extend it to $\Omega^1_{E/c}$. The corresponding $c$-derivation $D'$ satisfies $P\Delta_E(D')=Pa$, as required.
\end{proof}

\begin{corollary}\label{cor:trans}
For the minimal tuple, $\trdeg_k K=s$. Over any field extension $E/K$, a plane $U$ satisfying the hypotheses of Lemma~\ref{lem:res} with $Dy_1\ne0$ satisfies $A_E+U=E^N$.
\end{corollary}
\begin{proof}
The plane assertion follows from Lemmas~\ref{lem:excluded} and~\ref{lem:res}. If $D$ on $K$ belongs to the kernel of $\Delta_K$, apply the same argument with $U=0$ to any $y_j$ moved by $D$. Hence $D$ kills every $y_j$ and then every $z_j$. It kills $k$, so $D=0$. Thus $\dim_K\Der_{\Q}(K,K)=N-1$. This dimension equals the transcendence degree by separability.
\end{proof}

\section{From the arithmetic mean to tangency}\label{sec:sheet}
\subsection{The geometric setting}
Let $W$ be a smooth affine open in the algebraic locus over $k$ of
$x=(\tau,z_1,\ldots,z_s,y_1,\ldots,y_s)$. Write its coordinate functions as $(t,z_1,\ldots,z_s,y_1,\ldots,y_s)$. The evaluation at $x$ identifies $k(W)$ with $K$. We can shrink over $k$ while retaining $x$. Take $t$, $y_i$ and $y_i-1$ invertible. The last condition is possible because $\exp z_i=1$ would imply $z_i\in\Z\tau$. By Corollary~\ref{cor:trans} the dimension of $W$ is $s$.

Let $G=\Gm\ltimes\Ga^s$ with multiplication $(a,b)(a',b')=(aa',b+ab')$. Near $x$ choose branches of the logarithms agreeing with $z_i$ there. Put
\[
 \Phi=\left(\frac{t}{\tau},\frac{z-\log y}{\tau}\right),\qquad
 \Phi_p(w)=\Phi(p)^{-1}\Phi(w).
\]
Here $z$ and $y$ in the translation coordinate have indices $1,\ldots,s$. Identify $T_1G$ with $\C^N$ and define the algebraic map of tangent bundles
\[
  B_p(v)=\big(dt(v), (dz_i(v)-dy_i(v)/y_i)_{i=1}^s\big),
  \qquad A_p=B_p(T_pW).
\]
In $\Phi$ the denominator $\tau$ is a fixed complex number, while $t$ is a coordinate function. Differentiation after the left translation cancels the logarithms and gives $d(\Phi_p)_p=B_p/t(p)$, so its image is $A_p$. At the generic point this map $B$ is $\Delta_K$. By Lemma~\ref{lem:excluded}, after shrinking $W$ the rank is everywhere $s$. In particular $A_p$ is a hyperplane. In this section the differentials on $W$ are ordinary differentials of coordinate functions. The identity with the field calculation is at the generic point.

\subsection{The precise arithmetic input}
Write $S_h(a)=\binom{a+h}{h}$ for $a,h\ge0$. A $j$-jet test below retains degrees strictly less than $j$. Let $H\subset G_{\C}$ be a subgroup of the form
\[
                 \Lambda b=r(a-1),
\]
where $\Lambda$ has full row rank, with the empty system allowed. Its closure in affine coordinates is an affine plane through $1=(1,0)$. Write $U=\Lie H$ and $h=\dim U$, so $1\le h\le N$. For $d\ge1$ let $P_d$ be the complex polynomials in $(a,b)$ of total degree at most $d$. Write $I_d$ for those vanishing on $H$ and $Q_d=P_d/I_d$. Then $q=\dim Q_d=S_h(d)$.

Shrink $W$ over $k$ to fix a single system of \'etale coordinates and include $y_1$ among the coordinates of a closed affine embedding. These choices precede $d,n$. Fix $n\ge1$. Let $\mathcal T$ consist of the monomials in those \'etale coordinates of degree $<n$, including $1$. On $Q_d$ define decreasing subspaces $F_p^j$, $1\le j\le n$, by requiring that the class have a representative $P$ for which some $P_T\in I_d$ satisfy
\begin{equation}\label{eq:flag}
 P\circ\Phi_p+\sum_{T\in\mathcal T}T\,(P_T\circ\Phi_p)
                      \in\mm_p^j\subset\OO_{W^{\rm an},p}.
\end{equation}
Here $\mm_p$ is the maximal ideal of holomorphic germs at $p$. A change of representative is absorbed by the correction with $T=1$. Define the truncated mean
\[
             \mu_p(d,n)=\frac1q\sum_{j=1}^n \dim F_p^j .
\]
These are the complexified quotient steps of \cite[\S5.1, (5.1) and Lemma~5.2]{SC}. The description by corrections will suffice.

\begin{inputthm}[OpenAI, fine sheets and mean order]\label{in:sheets}
For the point and locus above there is $B_0>0$ independent of $d,n$. For each fixed pair $d,n\ge1$, there is a sequence of nonempty smooth analytic sheets $S_\nu\subset W(\C)$ converging uniformly to $x$ and corresponding subgroups $H_\nu$ of the indicated form. For all sufficiently large $\nu$ and all $p\in S_\nu$ the following hold.
\begin{enumerate}
\item The restriction of $y_1$ to $S_\nu$ is a submersion. The germ $\Phi_p(S_\nu,p)$ lies in $(H_\nu,1)$.
\item With the same $H_\nu$ and the filtration \eqref{eq:flag}, one has $\mu_p(d,n)\le B_0d$.
\end{enumerate}
\end{inputthm}
\begin{proof}[Source of the input]
The marked endpoint $y_1$ is transcendental, $x$ is generic over $k$, and $W$ is smooth. These are the locus hypotheses of \cite[\S4]{SC}. Its \S4.1 constructs the fine sheets as graphs with $y_1$ among the coordinates, and \S4.2 gives the inclusion and the affine equations for $H_\nu$. Use the common spreading there for degrees $1,d$ and the jet system of order $n$. The second assertion is exactly \cite[Proposition~6.1]{SC} with $B_0=\max\{1,(3-\eta_0)/\eta_0\}$ in that paper's notation. In particular the last paragraph of its proof gives uniformity over the sheet. These results use the approximation, orbit and simultaneous comparison estimates of \cite{Periods}. We only invoke them after fixing $d,n$. The groups and sequences may depend on that choice.
\end{proof}

\subsection{The first-order test}
We use the Taylor corrections of \cite[Lemma~5.2]{SC} in the transverse case. Here the quotient admits an exact count in $h-1$ local variables. The bound is uniform in the point and the subgroup.

\begin{lemma}\label{lem:jet}
If $U\not\subseteq A_p$, then for $1\le j\le n$
\begin{equation}\label{eq:codim}
          \codim_{Q_d} F_p^j\le S_{h-1}(j-1).
\end{equation}
Consequently, for an integer $L\ge1$ and $n=Ld$,
\begin{equation}\label{eq:mean}
 \mu_p(d,Ld)\ge Ld-\frac{S_h(Ld-1)}{S_h(d)}
                 \ge Ld-L^h .
\end{equation}
\end{lemma}
\begin{proof}
Let $\ell_1,\ldots,\ell_{N-h}$ be independent affine linear equations cutting out the plane of $H$. Since $A_p$ is a hyperplane, $A_p+U=\C^N$. Thus the germs $g_i=\ell_i\circ\Phi_p$ have independent differentials at $p$. They form the first $N-h$ members of a local analytic coordinate system on $W$. The number of remaining coordinates is $s-(N-h)=h-1$. In particular the vector space
\[
           R_j=\OO_{W^{\rm an},p}/(g_1,\ldots,g_{N-h},\mm_p^j)
\]
has dimension $S_{h-1}(j-1)$, also when $h=1$ or $h=N$.

Pullback induces $Q_d\to R_j$ since the affine ideal of the plane is generated by the $\ell_i$. If a class maps to zero, write $P\circ\Phi_p=\sum_i a_i g_i$ modulo $\mm_p^j$ with analytic $a_i$. Each $a_i$ can be replaced by its Taylor polynomial of degree $<j$ in the chosen \'etale coordinates centred at $p$. Translating the origin preserves the degree, so the replacements are combinations of $T\in\mathcal T$. Taking their negatives times $\ell_i$ supplies the $P_T$ in \eqref{eq:flag}, because $d\ge1$. Thus the kernel is contained in $F_p^j$. This proves \eqref{eq:codim}. In fact each correction in \eqref{eq:flag} belongs to the ideal of the $g_i$ after pullback, so the kernel equals $F_p^j$. When $j\le d+1$ the bound is exact. Indeed $d(\Phi_p)_p$ is injective on $T_pW$, so $h-1$ affine linear forms vanishing at $1$ pull back to local coordinates on the common zero set of the $g_i$. Their monomials of degree $<j$ map onto a basis of $R_j$.

Summing and using $\sum_{j=1}^n S_{h-1}(j-1)=S_h(n-1)$ gives the first inequality of \eqref{eq:mean}. For the second, each factor in
\[
          \frac{S_h(Ld-1)}{S_h(d)}
             =\prod_{i=1}^h\frac{Ld-1+i}{d+i}
\]
is at most $L$.
\end{proof}

\begin{proposition}[Tangency along a whole sheet]\label{prop:tangent}
Choose integers
\begin{equation}\label{eq:choices}
 L>B_0,\qquad d>\frac{L^N}{L-B_0},\qquad n=Ld.
\end{equation}
For all sufficiently large $\nu$,
\[
 U_\nu=\Lie H_\nu\subseteq A_p,\qquad
 B_p(T_pS_\nu)\subseteq U_\nu\qquad(p\in S_\nu).
\]
\end{proposition}
\begin{proof}
Failure of the first inclusion at any point gives $\mu_p(d,n)\ge Ld-L^h>B_0d$ by Lemma~\ref{lem:jet} and $h\le N$. This contradicts Arithmetic input~\ref{in:sheets}. Differentiate the sheet inclusion there for the second.
\end{proof}

\begin{remark}\label{rem:terminal}
As in the opening argument of \cite[\S6]{SC}, only the last step is needed if we allow a larger degree. Indeed $\mu_p(d,n)\ge n\dim F_p^n/q$. Under the same failure assumption this gives $\mu_p(d,Ld)\ge Ld-hL^h$, since $nS_{h-1}(n-1)=hS_h(n-1)$. It suffices to replace $L^N$ in \eqref{eq:choices} by $NL^N$. For a line the quotient in the proof has dimension one at every order. Geometrically, the transverse intersection is then a single reduced point.
\end{remark}

\subsection{Why a first derivative is sufficient}
One can see the difference from the subgroup argument already in two coordinates. At $(1,0)$ the curve $b=(a-1)^2$ has the same tangent as the line $b=0$, yet the line is not contained in the curve as a germ. Higher powers in place of the square make the order of contact arbitrarily large. Thus it would be wrong to infer the original subgroup inclusion from Proposition~\ref{prop:tangent}.

What distinguishes this situation is that each plane persists as the base point moves on a sheet. The ambient tangent image $A_p$ can move with $p$. The smaller space $U_\nu$ stays fixed on $S_\nu$. We record these data together, before taking a closure. This allows a tangent to move the marked coordinate while fixing the entries of a matrix for the plane. Both conditions are needed to apply Lemma~\ref{lem:res}.

\begin{example}[The count in dimension two]\label{ex:surface}
Suppose $h=2$. Failure of inclusion would leave one coordinate on the transverse intersection. Modulo order $j$ the possible remainders are spanned by $1,u,\ldots,u^{j-1}$. Among $q=(d+1)(d+2)/2$ independent classes, at most $j$ conditions are lost at level $j$. Consequently
\[
 \mu_p(d,n)\ge n-\frac{n(n+1)}{(d+1)(d+2)}.
\]
For illustration, if $B_0=2$, choose $n=3d$ and $d=10$. The right side is $30-930/132>20$, contradicting the assumed upper bound. The value of $B_0$ here is hypothetical. Only its independence of both indices matters.
\end{example}

\section{Keeping the plane fixed under differentiation}\label{sec:transfer}
A tangent inclusion at a single limiting point would lose the information that the plane is constant as the endpoint varies. The following argument retains this information using algebraic equations for tangent vectors.

\begin{proposition}[Incidence of sheets and planes]\label{prop:transfer}
In the setting of Proposition~\ref{prop:tangent}, there are a finitely generated field extension $E/K$, a plane $U\subseteq A_E$ and a derivation $D$ of $E$ over $k$ such that
\[
          Dy_1=1,\qquad \Delta_E(D)\in U,\qquad
          U\text{ has a basis in }(\ker D)^N .
\]
\end{proposition}
\begin{proof}
Discard the finitely many initial sheets for which the two inclusions have not been established. Pass to infinitely many sheets with the same $h$. Fix one standard affine chart of the Grassmannian containing infinitely many of their planes and take this subsequence. In the chart a plane is the column span of a matrix $C(u)$ with a fixed identity minor and variable remaining entries $u$. Let $u_\nu$ represent $U_\nu$. Take the reduced closed set defined by all equations over $k$ vanishing on
\[
                 \mathcal B=\bigcup_\nu S_\nu\times\{u_\nu\}
                      \ \subset W\times\mathbb A^{h(N-h)} .
\]
Its projection is dense in $W$ over $k$. Indeed any regular function over $k$ on $W$ vanishing on the sheets vanishes at $x$ by convergence, hence vanishes identically by genericity. Choose an irreducible component $Z$ dominating $W$. Since $k$ is algebraically closed the components are defined over $k$. Remove the other components and restrict to a nonempty smooth open of $Z$. The points of $\mathcal B$ there are Zariski dense over $k$.

Because $B$ has constant rank, the condition $\im C(u)\subseteq A_p$ is closed, as is seen by augmenting a local matrix for $B$ by the columns of $C(u)$. Hence at the generic point of $Z$ the columns span a plane $U\subseteq A_E$ for $E=k(Z)$. Here dominance supplies $K\hookrightarrow E$ and the equality of images follows from scalar extension.

On $Z$ consider the linear equations for $v\in T_{(p,u)}Z$ and $b\in\C^h$
\begin{equation}\label{eq:inc}
     du(v)=0,\qquad dy_1(v)=1,\qquad B_p(d\pi_W(v))=C(u)b ,
\end{equation}
where $\pi_W$ is projection and functions are pulled back as necessary. At a point of $\mathcal B$ in the chosen open, the germ of the corresponding sheet with its fixed chart coordinate lies in $Z$ since the other components are absent locally. A sheet tangent normalized by $dy_1=1$ solves \eqref{eq:inc} by Proposition~\ref{prop:tangent}.

In algebraic local frames the ranks of the coefficient and augmented matrices take their generic values on a common nonempty open over $k$. By density this open contains a point admitting a solution. Hence the ranks agree over $E$, and linear elimination gives a solution over $E$. The resulting rational section of the tangent bundle of $Z$ defines a $k$-derivation $D$ of $E$. The first equations make $C(u)$ constant under $D$ and the others give the required identities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:sc}]
If the forms of an independent tuple were dependent, Section~\ref{sec:min} would give a minimal tuple and a hyperplane $A_E$ in every extension. Apply Arithmetic input~\ref{in:sheets} at the fixed indices \eqref{eq:choices}. Propositions~\ref{prop:tangent} and~\ref{prop:transfer} produce a plane $U\subseteq A_E$ for which Corollary~\ref{cor:trans} gives $U+A_E=E^N$. This contradicts properness. Rational linearity gives the rank assertion for an arbitrary tuple by selecting a basis from it. All the forms lie in the complex span of the differentials of $\Q(u,\exp u)$. That span has dimension equal to the transcendence degree by extending a transcendence basis. This proves \eqref{eq:sc}.
\end{proof}

The role of tangency is limited but decisive. It forces the plane into the discrepancy hyperplane. The opposite constraint comes from differentiating while the plane is fixed. Neither the limiting subgroup nor the order of its contact with the image has to be determined.

\subsection*{A guide to the arithmetic argument}
This completes the deduction from the stated inputs of \cite{SC}. We now return to the same minimal tuple and examine the arithmetic route of \cite{Lean}. Its central comparison concerns a vector of $r$ polynomial moments and the one number obtained by evaluating at zero. Here length denotes the additive size of a measured state in the sense of \cite{Lean}. A state encodes the information retained at the chosen digit scales. We use only the order, transport and length laws stated below.

\begin{enumerate}
\item Fix a positive rate $\delta$ from the approximation margin, then choose the degree $d$ and order $m$. Both are fixed before measuring the samples. The plane is transverse by the projected residue.
\item Simultaneous measurement permits comparison of $r$ scalar outputs, one for each interpolation point. Their total length is at most the length of the vector at any one sample. Moving the smallest output back to zero gives \eqref{eq:packstop}.
\item On this same plane, each missing jet condition forces part of the vector to occur at a high filtration degree. Enough missing conditions force the length of the vector to be strictly less than $r$ times that of the scalar at zero.
\end{enumerate}

The contradiction depends on the choice of sample being allowed to follow the measurement. It would not follow by measuring the vector afresh after picking a favourable scalar. Sections~\ref{sec:packet}--\ref{sec:graded} give the argument in this order. Section~\ref{sec:auxiliary} can be read independently as a finite polynomial calculation.

\section{From approximation packets to one simultaneous measurement}\label{sec:packet}

Return to the hypothetical minimal tuple of Section~\ref{sec:min}. We describe a different use of its projected residue. Here the plane comes from integer matrices at increasingly fine scales. Its dimension $q$ will stay fixed, although the matrix may change at every scale. Here $q$ denotes the dimension of the plane, whereas in Section~\ref{sec:sheet} it denoted the dimension of a polynomial quotient. This section spells out two choices in the arithmetic argument of \cite{Lean}. The first concerns what to retain from an approximating sheet. The second fixes the rate of a measurement before choosing the degree on which it will be used.

\subsection{The data at one scale}
Write $\kappa$ for the scale, $H_0$ for the complexity of the sheet, and $\tau=2\pi i$. A packet $\mathcal P(u)$ is a set of automorphisms of $\C$ over $\Q$ realizing a prescribed return at a finite level of a tower of square roots. Its mass is evaluated by a product-formula mean $\mu$ on places. For the choices below we use just the bounds on mass and height. For an automorphism $\sigma$ we use $\sigma(\widetilde y)$ for its coordinatewise action, with no assumption of continuity. We retain the following inputs from \cite{Lean}, in
\ofile{Schanuel/PolynomialGap/Sheets}{\code{PolynomialGap/Sheets}},
\ofile{Schanuel/Orbit/Sheet}{\code{Orbit/Sheet}} and
\ofile{Schanuel/Places/Packet}{\code{Places/Packet}}.

\begin{enumerate}
\item There is a family of sheets with $\kappa\to\infty$, $1\le H_0=\kappa^{o(1)}$ and a fixed $0<\xi<1$. Here a subpower upper bound means an eventual bound by $\kappa^\epsilon$ for each $\epsilon>0$. A sample $\widetilde y,\widetilde z$ at the centre preserves the marked coordinate $\widetilde y_1=y_1$.
\item At all sufficiently late scales the orbit data include a positive integer $p$ and an integral $N\times q$ matrix $W$ with $q$ pivot rows forming $pI_q$, including the period row. The integer $p$ and the entries of $W$ are bounded in absolute value by $(2H_0)^A$ for a fixed $A$. For every depth $h$ and $u\in\Z^q$, an automorphism $\sigma\in\mathcal P(u)$ has a logarithm vector $L_\sigma$ with
\[
 L_{\sigma,0}=\tau,\qquad \exp L_\sigma=\sigma(\widetilde y),\qquad
 p x=W x_{\rm piv}\quad(x=\widetilde z,\ L_\sigma).
\]
The identity lies in $\mathcal P(0)$. The prescribed return is
\[
 \sigma\left(\exp\frac{L_1+\tau Wu}{2^h}\right)=\exp\frac{L_\sigma}{2^h},
\]
coordinatewise, with $L_1$ denoting the lift at the identity. The conjugate samples approximate $(y,z)$ to within $\exp(-\kappa^{1+\xi})$ and $L_\sigma$ approximates $z$ to within $\exp(-\kappa^{1+\xi/2})$.
\item For the class of means supplied by calibration, a fixed positive integer $C$ suffices at every such scale and depth. There is one admissible $\mu$ with sample heights at most $(2H_0)^C$ and
\[
                \mu(\mathcal P(u))\ge
                 \frac{\kappa^{\xi-1}}{(2H_0\,2^h)^C}
                 \qquad(u\in\Z^q).
\]
\end{enumerate}

\begin{lemma}[Selection at prescribed precisions]\label{lem:select}
Set $\eta=\xi/(3+2C)$. For each $j\ge 1$ one can select one scale $\kappa\ge j$ and one such family of packets, with a common depth $h\ge2$ and mean, so that
\begin{equation}\label{eq:packet-scale}
 \kappa^\eta\le 2^h\le\kappa^{2\eta},\qquad
 \mu(\mathcal P(u))\ge\kappa^{2\eta-1}\qquad(u\in\Z^q).
\end{equation}
One can require the automorphisms to fix $i=\sqrt{-1}$ and bound $p$, the absolute entries of $W$ and the sample heights by $\kappa^{1/(j+1)}$. Along a subsequence tending to infinity the pivot rows are fixed.
\end{lemma}
\begin{proof}
Put $c=1/(j+1)$. Choose a sufficiently late scale with
\[
 4(2H_0)^A\le\kappa^c,\qquad
 (2H_0)^C\le\min(\kappa^c,\kappa^\eta),\qquad \kappa^\eta\ge2.
\]
Take the first power of two strictly above $\kappa^\eta$. It is at most $2\kappa^\eta\le\kappa^{2\eta}$. The mass bound is at least
$\kappa^{\xi-1-\eta-2C\eta}=\kappa^{2\eta-1}$.
Replace $(p,W)$ by $(4p,4W)$ and use the old packet at $4u$ for the new packet at $u$. This preserves the plane. Raising the period coordinate of the return identity to $2^{h-2}$ gives $\sigma(i)=i$. Finally one of the finitely many pivot sets occurs infinitely often. Order its rows consistently, permuting the columns accordingly.
\end{proof}

The original \ofile{Schanuel/Approximation/Packets}{\code{Approximation.calendar}} already uses recurring pivots and the precisions $1/(j+1)$. The change in \code{Sparse.sequence} concerns the order of the choices. The upstream argument first supplies a packet for arbitrary precision and arbitrary scale threshold independently. Here one asks only for the indicated pairs. They are cofinal, since for any precision $c>0$ and threshold $B$ we can take $j\ge B$ with $1/(j+1)\le c$. This reorganizes the selection without improving the arithmetic approximation itself. Each choice still supplies \emph{all} returns $u$ for its scale. In particular, we can choose the sample indices after the degree has been fixed.

\subsection{Displacement and transversality}
Let $\chi_\sigma\in\Z_2^\times$ be the action of $\sigma$ on the $2$-power roots of unity. Define $b_\sigma\in\Z_2^N$ at each level $l\ge1$ by
\[
 \sigma(\exp(L_1/2^l))=
 \exp(L_\sigma/2^l)\exp(\tau b_\sigma/2^l),
\]
using representatives modulo $2^l$. The quotient is a vector of $2^l$-th roots of unity, and squaring gives compatibility. Thus for $\sigma\in\mathcal P(u)$,
\begin{equation}\label{eq:shifts}
 p b_\sigma=W(b_\sigma)_{\rm piv},\qquad
 b_\sigma\equiv-\chi_\sigma Wu\pmod{2^h}.
\end{equation}
Indeed the plane equations for $L_1,L_\sigma$ give the first identity modulo $2^l$ for every $l$, whereas the prescribed return gives the second at the chosen depth alone.

To pass from samples to a field we use the coherence result of
\ofile{Schanuel/Approximation/Coherence}{\code{Approximation/Coherence}} in \cite{Lean}.
Let $\Omega$ be the field of complex sequences modulo equality on a set in a fixed nonprincipal ultrafilter. Brackets denote classes. The construction in the adapted \code{PacketSequence.realize} embeds $K_0=\Q(y,z)$ in a subfield $F\subset\Omega$ by the sampled generators. Passing from $K_0$ to $k(y,z)$ in Section~\ref{sec:min} is algebraic, so the absolute differential ranks and excluded directions used there hold over $K_0$ as well. We use $F$ locally for this coherent field throughout Sections~\ref{sec:packet}--\ref{sec:graded}. The field $F$ contains $[p]$ and the entries of $Q_0=[W/p]$. Each fixed element of $K_0$ is approximated at the packet places to within $\exp(-\kappa^{1+\eta})$, and each element of $F$ has absolute value at most $\exp(\kappa^{1-\eta})$, eventually along the ultrafilter. These conclusions use arithmetic coherence, well beyond the subsequence choice in Lemma~\ref{lem:select}.

\begin{lemma}\label{lem:packet-transverse}
For the embedded tuple one has $A_F+\im Q_0=F^N$.
\end{lemma}
\begin{proof}
Choose a derivation $D$ of $\C$ over $\Q$ with $Dy_1=1$ by extending a transcendence basis containing $y_1$. Its componentwise extension to $\Omega$ kills $Q_0$ and moves $[\widetilde y_1]$. Apply $D$ to the plane equation for $\widetilde z$ and the additive map $x\mapsto D(\exp x)/\exp x$ to that for $L_1$. Subtracting shows
\[
 p r=W r_{\rm piv},\qquad r=D\widetilde z-D\widetilde y/\widetilde y.
\]
Consequently $[r]$ belongs to the column span over $\Omega$. Corollary~\ref{cor:trans}, applied over $K_0$, gives $A_\Omega+\im_\Omega Q_0=\Omega^N$. Lemma~\ref{lem:descend} descends this equality to $F$. There is no need for $D$ to preserve $F$.
\end{proof}
In particular $Q=\tau Q_0$ has the same column span, with $\tau$ now read in the embedded field.

\subsection{The order of the measurement choices}
The measurement associates weights $a_v(j)$ to the levels of a filtration at each sample $v$, up to the largest degree needed in a finite diagram. The numerical requirement is $a_v(0)=0$ and $\delta\le a_v(j+1)-a_v(j)\le1$. The lower bound must be fixed before choosing the polynomial degree $d$ and order $m$.

The original \ofile{Schanuel/ScalarTest/Scalar}{\code{edge\_bandTest}} gives $(1-\beta)/2$ for $0<\beta<1$. The final weakening in \ofile{Schanuel/ScalarTest/Active}{\code{seed\_edge}} passes on $(1-\beta)/3$. Keeping the former bound through the grid interpolation and active filtration, choose
\begin{equation}\label{eq:beta}
 \beta=1-\eta/4,\qquad \delta=(1-\beta)/2=\eta/8,\qquad a_*=3\eta/8 .
\end{equation}
Here $a_*$ is the reserve exponent for the width, with $0<a_*<\eta/2$ and $1-a_*<\beta$. Once $d,m$ have been chosen, take the generated path diagram for that pair. Here a diagram is a finite family of objects and maps along which the measurements must be compatible. Its size determines the required degree bound. Its samples are indexed by the $r=\binom{d+q}{q}$ monomials of degree at most $d$ in the pivot variables, with integer evaluation points $u_v$.

For these samples the measurement existence theorem of \cite{Lean} gives, for each $v$, a countable exceptional set of exponents. Outside it, for $0<\gamma<\beta$, all sufficiently large integral radii work. Choose $\gamma$ in $(1-a_*,\beta)$ outside the union of these sets, and take the maximum of the finitely many radius thresholds. This is the argument of \ofile{Schanuel/Specialization/Simultaneous}{\code{Specialization.simultaneous}}. The intermediate scale $\kappa^\gamma$ exceeds $\kappa^{1-\eta}$ as required.

A common exponent and radius alone do not relate the measurements. We retain calibration, synchronization and transport along the diagram from \cite{Lean}. In \code{measure\_selected} the boundary data are requested only at the initial vertices of this diagram. For each sample and scale index, the possible permutations of the finite digit labels form a finite set. Exactly one fibre of the permutation map belongs to the inner ultrafilter. Choosing a representative there fixes an automorphism from the packet at $u_v$ and its transport for all the initial vertices. Synchronization supplies the boundary relations for the family, and the compatible maps of the diagram propagate them to the moment space. The resulting measured states have a common centre after transport, with digit width $O(\log\kappa)$. This joint conclusion is essential to the length comparison.

The original \ofile{Schanuel/Specialization/Contradiction}{\code{no\_premise}} also ends by using one diagram. What changes is the scope of the existence assertion. Instead of supplying measurements for arbitrary admissible plans and degree bounds with a boundary rule for every eligible vertex, it suffices to supply this particular family with its common transport data. The limits taken afterwards may depend on $d,m$.

\section{Packing moment evaluations by division}\label{sec:division}

There are as many sample points as there are monomials. We need to show that
at least one scalar measurement costs at most the corresponding fraction of
the total length. The obstacle is that interpolation over $\Q$ need not be
invertible on binary digits. In
\ofile{Schanuel/MomentPacking/Matching}{\emph{Matching}} of \cite{Lean},
division first gives an approximate inverse. Hall's theorem then yields a
permutation close to the joint evaluation map. We retain the quotient
itself, control its additive defect, and pull back a length inequality in
only one direction.

\subsection{How much denominator is needed?}
Fix a degree $d$ and a number $q$ of variables. Write
$V=\{\alpha\in\Z_{\ge0}^q:|\alpha|\le d\}$ and $r=|V|=\binom{q+d}{q}$.
Choose $u_v\in\Z^q$, $v\in V$, so that $B=(u_v^\alpha)_{\alpha,v}$ is
nonsingular. Indeed, evaluations on $\{0,\ldots,d\}^q$ span the dual of
the polynomial space, by successive univariate interpolation. Select a
basis. At a nonzero integer scale $p$ the matrix taking coefficients to
values at $p u_v$ is
\[
 M=B^{\mathsf t}\operatorname{diag}(p^{|\alpha|}).
\]
The full determinant in
\ofile{Schanuel/MomentPacking/Evaluation}{\code{sampleMatrix\_det}} of \cite{Lean} contains the power
$p^{\sum_\alpha|\alpha|}$. Instead put
\begin{equation}\label{eq:divnumerator}
 C=\operatorname{diag}(p^{d-|\alpha|})\operatorname{adj}(B^{\mathsf t}),
 \qquad c=p^d\det B.
\end{equation}
Multiplication gives $MC=cI_r$. For fixed $q,d$ the entire dependence of
this denominator on $p$ is through the largest degree. For instance, at
$0,p,2p$ the quadratic evaluation matrix has determinant $2p^3$, whereas
\eqref{eq:divnumerator} uses $2p^2$. No assertion of minimality is needed.

\subsection{Two finite error sets}
For an integer $b\ge0$, put $T=2^b$ and $G=(\Z/T\Z)^r$. The two digit
coordinates of a complex label are handled by taking $G\times G$.

\begin{lemma}\label{lem:divcarry}
For integral matrices with $MC=cI_r$, $c\ne0$, there is a map $g:G\to G$
such that, writing $a=|c|$,
\[
 \#\{Mg(x)-x:x\in G\}\le a^r,\qquad
 \#\{g(x+y)-g(x)-g(y):x,y\in G\}\le 5^r .
\]
\end{lemma}
\begin{proof}
Changing the signs of both $C$ and $c$ if necessary, take $c=a$.
Lift each digit to $0\le\widetilde x<T$ and write
$\widetilde x=a v_x+s_x$ with $0\le s_x<a$. Apply this componentwise and
take $g(x)=Cv_x\bmod T$. Then $Mg(x)-x=-s_x\bmod T$. For the second
bound work in one coordinate. The carry $\epsilon$ is either zero or one,
and
\[
 v_{x+y}-v_x-v_y
    =\left\lfloor\frac{s_x+s_y-\epsilon T}{a}\right\rfloor .
\]
For $\epsilon=0$ there are at most two values. For $\epsilon=1$ the
argument of the floor ranges over an interval of length less than two,
hence there are at most three. Taking products and applying $C$ proves
the claim.
\end{proof}

For example, multiplication by $2$ modulo $8$ misses all odd residues.
Division by $2$ followed by multiplication returns either $x$ or $x-1$.
The errors in additivity of the quotient belong to $\{0,1,-4,-3\}$.
The five-value bound is attained for this construction. For $M=3$, $C=1$ and $T=16$, the pairs $(0,0),(1,2),(1,15),(2,14),(3,15)$ give defects $0,1,-5,-4,-6$ modulo $16$, respectively. This example shows sharpness for the specified quotient map. The length argument uses only the number of possible errors.

Let $H=\log\kappa$ tend to infinity along the given ultrafilter.
A family of finite error sets $E$ is \emph{thin} if $\log\max(1,\#E)=o(H)$.
Maps are \emph{near} if their differences have thin range, and a map
is \emph{quasi-additive} if its additive defects have thin range.
For two digit coordinates the preceding bounds become $a^{2r}$ and $5^{2r}$.
The arithmetic estimate $\log|p|=o(H)$ and \eqref{eq:divnumerator}
therefore give a quasi-additive $g$ with $Mg$ near the identity,
uniformly in $b$. Fixing $d,q$ before taking this limit is essential to
this deduction. The formal proof of \code{section\_iAct} only uses
thinness. The explicit five-value estimate is a refinement on paper.

\subsection{Why a right inverse suffices}
We spell out the part of OpenAI's limit-state calculus \cite{Lean}
used here. A limit state on a family of digit groups $X$ has a length
$\ell$ in the ordered space of real germs and a lower reference state
$0_X$ of length zero. The band $[0,1]$ consists of states bounded
between this state and the upper reference state at level one. Write
$A\xrightarrow{f}B$ for an admissible map of states. These maps compose,
are unchanged under near replacement of their underlying maps, and satisfy
$A\xrightarrow{\rm id}B$ exactly when $B\le A$. For quasi-additive
$g:Y\to X$, the pullback $g^*A$ at lower bound zero satisfies
\[
 g^*A\xrightarrow{g}A,\qquad 0_Y\le g^*A,\qquad g^*0_X=0_Y.
\]
The directed defect $D$ satisfies $D(A,A')=\ell(A)-\ell(A')$ for
$A'\le A$, length is monotone, and
$D(g^*A,g^*A')\le D(A,A')$. These are the properties of
\code{back} in
\ofile{Schanuel/Growth/PushPull}{\emph{PushPull}} and
\ofile{Schanuel/Growth/Adjunction}{\emph{Adjunction}}, with the order
conventions of \ofile{Schanuel/Growth/State}{\emph{State}} and
\ofile{Schanuel/Growth/Morphisms}{\emph{Morphisms}}.

\begin{lemma}\label{lem:divlength}
If $0_X\le A$, $A\xrightarrow{f}B$ and $g$ is quasi-additive with
$fg$ near the identity on $Y$, then $\ell(B)\le\ell(A)$.
\end{lemma}
\begin{proof}
Composition gives $g^*A\xrightarrow{fg}B$, so $B\le g^*A$. Thus
\[
 \ell(B)\le\ell(g^*A)=D(g^*A,g^*0_X)\le D(A,0_X)=\ell(A).
\]
\end{proof}

\subsection{From joint sampling to one evaluation}
Write $X_w$ for the transported restricted state at sample $w$ and $f_v$
for the scalar evaluation at sample $v$. We use the following inputs
from the diagram and transport constructions in \cite{Lean}. The states
$X_w$ belong to the band $[0,1]$ and are related at a common centre.
The $2$-adic row $f_v$ coincides with row $M_v$ on digits up to the
arithmetic depth. At such widths, for each fixed $v$, the largest target
$P_{vw}$ in the band admitting $X_w\xrightarrow{M_v}P_{vw}$ has length
independent of $w$. Indeed $M_v$ is a common operation across the
samples $w$, even though it may vary with the scale. The product state $\prod_vP_{vw}$ has length
$\sum_v\ell(P_{vw})$ and receives the map $M$ from $X_w$.
These facts use the common centre of the diagram and the product law
for registers. They would not follow from separate measurements.

Still at these widths, let $R_v$ be any output state in the band with
$X_v\xrightarrow{f_v}R_v$. By the defining maximality of the forward
state, $R_v\le P_{vv}$. For each $w$, Lemmas~\ref{lem:divcarry}
and~\ref{lem:divlength} give
\begin{equation}\label{eq:divpack}
 \sum_v\ell(R_v)\le\sum_v\ell(P_{vv})
     =\sum_v\ell(P_{vw})=\ell\Big(\prod_vP_{vw}\Big)\le\ell(X_w).
\end{equation}
The freedom to take smaller output states allows the extension
to wider bands. Under the grading laws of
\ofile{Schanuel/MomentPacking/Packing}{\emph{Packing}},
splitting a band into a low quotient and a high kernel preserves the
bounds and the centre relation on each piece and adds their lengths.
The same $2$-adic rows act on both pieces, since reduction and
multiplication by the power of two defining the kernel commute with
the matrix action. Hence
adding the two inequalities proves \eqref{eq:divpack} at the combined
width. The width is bounded by a fixed multiple of the arithmetic depth
by \ofile{Schanuel/MomentPacking/Transport}{\code{depth\_rate}}.
Repeated bisection, rounding the two halves down and up, reduces it to
the preceding case.

Take $R_v$ to be the maximal output in the band at each sample, and
choose $v$ of minimum output length. Using $w=v$ in
\eqref{eq:divpack} gives
\begin{equation}\label{eq:divstop}
                   r\ell(R_v)\le \sum_w\ell(R_w)\le\ell(X_v).
\end{equation}
Thus a strict reverse inequality need only be produced at this selected
sample. The selection comes \emph{after} simultaneous measurement.

Compare \code{permute\_iAct} in \cite{Lean} with the steps in the adapted
\code{MomentPacking} modules. These are \code{sample\_inverse},
\code{section\_iAct}, \code{length\_of\_section}, \code{pack\_const}
and \code{packet\_bound}.

\subsection{Why the selected evaluation can be taken at zero}\label{sec:return}
It remains to relate the scalar in \eqref{eq:divstop} to a single test on the original moment space. For the column $E_x$ of monomials through degree $d$ evaluated at $x$, define the integral moment matrix $J$ by
\[
             J E_x=p^d E_{(W/p)x}.
\]
The row of degree $a$ has a factor $p^{d-a}$ clearing its denominator. Fix one of the packet representatives at $u_v$ and abbreviate $c'=(b_\sigma)_{\rm piv}$, $\chi=\chi_\sigma$. In the transport of \cite{Lean},
\ofile{Schanuel/MomentPacking/Transport}{\code{MomentPacking/Transport}}, the ambient and pivot matrices $T,T'$ act on evaluation columns respectively by
\[
 T E_x=s E_{\chi x+b_\sigma},\qquad T'E_x=s E_{\chi x+c'},\qquad s=\chi^{m+1}.
\]
They are invertible over $\Z_2$ since $\chi$ is a unit. The two parts of \eqref{eq:shifts} have different uses. The exact equality gives $TJ=JT'$ by evaluation and interpolation over $\Q_2$. The congruence gives
\[
       x_v=-\chi^{-1}c'\equiv p u_v\pmod{2^h},\qquad
       T'E_{x_v}=sE_0 .
\]
Thus $f_v=E_{x_v}^{\rm t}$ is exactly the evaluation row needed for the argument on short registers.

Write $F_A$ for maximal forward image under the digit map $A$, and $Y_v$ for the measured state at $v$ restricted by $J^{\rm t}$ before transport. Transposing $TJ=JT'$ shows that restricting the transported state gives $X_v$ by the invertible relabelling $(T')^{\rm t}$ of $Y_v$. Moreover $E_{x_v}^{\rm t}(T')^{\rm t}=sE_0^{\rm t}$. Invertible relabellings preserve length and carry maximal targets to maximal targets by composition in both directions. Therefore $\ell(X_v)=\ell(Y_v)$ and $\ell(R_v)=\ell(F_{E_0^{\rm t}}Y_v)$. By \eqref{eq:divstop} at least one sample satisfies
\begin{equation}\label{eq:packstop}
                   r\ell(F_{E_0^{\rm t}}Y_v)\le\ell(Y_v).
\end{equation}
We will obtain a strict inequality in the opposite direction from the number of missing jet conditions. This explains why a one-sided estimate was sufficient.

\section{A finite polynomial estimate for a transverse plane}\label{sec:auxiliary}
The proof in Sections~\ref{sec:sheet}--\ref{sec:transfer} works with the analytic filtration \eqref{eq:flag}. The formal proof uses a different object, a differential jet over a field. Both arguments exploit the loss of one dimension under transversality. We give a polynomial estimate for the latter setting to clarify the relation. There is an index shift. In Section~\ref{sec:sheet} the $j$th test retains orders strictly below $j$. In the differential calculation an order-$m$ jet includes order $m$.

Let $K_0\subseteq E$ be fields of characteristic zero with $\trdeg_\Q K_0\le N-1$, $N\ge1$. Take $z\in K_0^N$, $y\in(K_0^\times)^N$ and an injective linear map $Q:E^q\to E^N$ satisfying
\begin{equation}\label{eq:auxtrans}
                   \im Q + \im\Delta_E=E^N.
\end{equation}
Let $\PP_{a,d}$ denote the polynomials of degree at most $d$ in $a$ variables over $E$. For $D\in\Der_{\Q}(E,E)$ put
\[
        L_DP=D_{\rm coeff}P+\sum_i (Dy_i/y_i)\partial_{X_i}P .
\]
Define $\II_{d,m}\subseteq\PP_{N,d}$ by requiring that every word of length at most $m$ in the $L_D$, including the empty word, applied to $P$ vanish at $z$. Restrict by $\rho P=P(z+QT)$ and put $C_Q(d,m)=\dim_E\rho\II_{d,m}$. Equivalently this is the codimension in $\PP_{q,d}^*$ of the functionals whose pullbacks annihilate $\II_{d,m}$.

The point is to find one polynomial with nonzero restriction. Its multiples will supply an entire simplex of independent restrictions. For example, if $q=1$ and we find one of degree $e_0$, multiplying its restriction by $1,T,\ldots,T^{d-e_0}$ gives $d-e_0+1$ independent polynomials.

\begin{proposition}[Auxiliary polynomial]\label{prop:aux}
For $0\le e_0\le d$ and $m\ge0$,
\begin{equation}\label{eq:aux}
 S_N(e_0)>S_{N-1}(m+e_0)\quad\Longrightarrow\quad
                  C_Q(d,m)\ge S_q(d-e_0).
\end{equation}
\end{proposition}
\begin{proof}
By the product rule $\II_{d,m}$ is the degree-$d$ truncation of an ideal, and $L_D$ lowers the vanishing requirement by at most one. We first establish the dimension bound
\[
                  \codim\II_{d,m}\le S_{N-1}(m).
\]
The maps $P\mapsto (L_{D_1}\cdots L_{D_j}P)(z)$ need not be linear. To count the conditions, use the dual operators on moment functionals $v$,
\[
        (\nabla_Dv)(P)=D(v(P))-v(L_DP).
\]
This is $E$-linear in $P$. Induction using the displayed identity gives that $\II_{d,m}$ is the common kernel of all words of at most $m$ dual operators applied to $\ev_z$. In detail, at the next step a polynomial must be in the previous kernel and all its $L_D$ must be in that kernel. This is precisely the recursion for the dual conditions.

Choose a transcendence basis of $K_0$ of size $t\le N-1$ and extend its partial derivatives to $E$ by killing a further transcendence basis. On $K_0$ their restrictions commute by separability. Their dual operators commute on columns over $K_0$ since $D_i(D_j y/y)=D_j(D_i y/y)$ for each component $y$. Every derivation on $E$ restricts on $K_0$ to an $E$-linear combination of these partials. On columns over $K_0$ the same linear combination therefore gives its dual operator, as one sees by evaluating on monomials. The rule $\nabla_D(av)=D(a)v+a\nabla_Dv$ now shows inductively that the columns are spanned by the $S_t(m)$ words indexed by multi-indices. This proves the bound.

Choose $D_j$ such that the columns $B_j=\Delta_E(D_j)$ complete $Q$ to an invertible matrix $A=[Q\ B]$. In coordinates $X=z+AU$, $U=(T,W)$, the operator $L_D$ becomes
\begin{equation}\label{eq:moving}
 D_{\rm coeff}-\big[A^{-1}\{\Delta_E(D)+(DA)U\}\big]\mathbin\cdot\partial_U .
\end{equation}
This follows by differentiating the substitution in the coefficients. For $D=D_j$ the only term lowering total degree is $-\partial_{W_j}$. The coefficient derivative and the term involving $DA$ preserve homogeneous degree.

By the hypothesis and the dimension bound there is $0\ne P\in\II_{e_0,m+e_0}$. Choose a monomial $T^aW^b$ of nonzero coefficient $c$ in its lowest nonzero homogeneous part. Apply $b_j$ copies of $L_{D_j}$ in a fixed order and restrict to $W=0$. The coefficient of $T^a$ is $(-1)^{|b|}b!c$. Indeed all operations must lower degree to reach that term, and only the indicated monomial contributes. Thus the resulting polynomial before restriction belongs to $\II_{e_0,m}$ and has nonzero restriction $R$. Lift any element of $\PP_{q,d-e_0}$ using the first $q$ coordinates of $A^{-1}(X-z)$. Multiplying by the polynomial just obtained gives
\[
                 R\PP_{q,d-e_0}\subseteq\rho\II_{d,m}.
\]
Multiplication by $R$ is injective. This proves \eqref{eq:aux}.
\end{proof}

\begin{corollary}\label{cor:aux}
Let $\delta>0$ be fixed. Choose an integer $M$ with $\delta M\ge4$ and set
\[
     e_0=N(2NM+1)^{N-1},\qquad d=2Ne_0,\qquad m=Md .
\]
Then $C_Q(d,m)>S_q(d)/2$ and $2dS_q(d)<\delta m C_Q(d,m)$.
\end{corollary}
\begin{proof}
For $T=2NM+1$ we have $m+e_0=Te_0$, so
\[
 S_{N-1}(m+e_0)\le T^{N-1}S_{N-1}(e_0)
     =\frac{e_0}N S_{N-1}(e_0)< S_N(e_0).
\]
Use Proposition~\ref{prop:aux} and
\[
   \frac{S_q(d-e_0)}{S_q(d)}
     =\prod_{j=1}^q\left(1-\frac{e_0}{d+j}\right)
     \ge1-\frac{qe_0}{d+1}>\frac12 .
\]
Multiplication by $4d$ yields the strict comparison.
\end{proof}

At fixed $\delta$ the multiplier $M$ is independent of $N$, although the degree is not.

\subsection{Counting with the actual degree available on each slice}
The argument with one polynomial has a second proof. It explains how to obtain the same bound from a transverse count of the kind used in \cite{Lean}. In coordinates $(T,W)$ the coefficient of $W^b$ has degree at most $d-|b|$ in $T$. Imposing a common smaller cutoff on every coefficient discards information.

\begin{proposition}[Truncated slices]\label{prop:truncated}
For $0\le e_0\le d$ and $C=C_Q(d,m)$ one has
\begin{equation}\label{eq:truncated}
 \sum_{\substack{b\in\mathbb N^{N-q}\\|b|\le e_0}} S_q(d-|b|)
       \le C S_{N-q}(e_0)+S_{N-1}(m+e_0).
\end{equation}
\end{proposition}
\begin{proof}
In the space of polynomials of total degree at most $d$, restrict the $W$-degree to at most $e_0$. Its dimension is the left side. Intersect with $\II_{d,m+e_0}$ at a cost of at most $S_{N-1}(m+e_0)$ dimensions by the dual estimate in Proposition~\ref{prop:aux}. For each $b$ in the sum, apply the word with $b_j$ copies of $L_{D_j}$ arranged in increasing index order, then restrict to $W=0$. The image lies in $\rho\II_{d,m}$.

Impose vanishing of the resulting maps in order of increasing $|b|$. On the common kernel of the shorter tests each new map is $E$-linear. Indeed every term in which an operator differentiates a scalar contains a shorter ordered subword applied to the polynomial. Its restriction vanishes. Thus each additional kernel costs at most $C$ dimensions. The final kernel is zero by the lowest-degree monomial argument of Proposition~\ref{prop:aux}, since the relevant $W$-degree is at most $e_0$. There are $S_{N-q}(e_0)$ tests.
\end{proof}

\begin{proof}[Second proof of Proposition~\ref{prop:aux}]
The successive increments of $S_q$ are nondecreasing, also for $q=0$ when they vanish. Therefore
\[
 S_q(d-|b|)\ge S_q(e_0-|b|)+S_q(d-e_0)-1.
\]
If $C<S_q(d-e_0)$, integrality bounds the last two terms together from below by $C$. Summing and counting monomials of degree at most $e_0$ by their $W$-part gives
\[
 S_N(e_0)+C S_{N-q}(e_0)\le C S_{N-q}(e_0)+S_{N-1}(m+e_0).
\]
Cancellation contradicts the hypothesis. This proof uses only \eqref{eq:truncated} after the transverse count.
\end{proof}

\subsection{A full count and two strict inequalities}
Taking $e_0=d$ in Proposition~\ref{prop:truncated} yields
\begin{equation}\label{eq:all}
               S_N(d)\le C S_{N-q}(d)+S_{N-1}(m+d).
\end{equation}
Take $\delta>0$ and $L$ a positive integer with $\delta L\ge2^N$. Set
\begin{equation}\label{eq:fullschedule}
          d=2N(2L+1)^{N-1},\qquad m=2Ld,\qquad r=S_q(d).
\end{equation}
The strict inequality in the last step of
\[
 2S_{N-1}(m+d)\le 2(2L+1)^{N-1}S_{N-1}(d)
        =\frac dN S_{N-1}(d)< S_N(d)
\]
gives $S_N(d)<2C S_{N-q}(d)$. The cancellation
\[
 \frac{S_q(d)S_{N-q}(d)}{\binom Nq S_N(d)}
    =\prod_{j=1}^{q}\frac{d+j}{d+N-q+j}\le1
\]
then gives $r<2\binom Nq C\le 2^NC$, since either parity class in the $N$th row of Pascal's triangle sums to $2^{N-1}$. It follows that
\begin{equation}\label{eq:flatstrict}
        2dr<\delta m C,\qquad dr<\delta(m+1)C .
\end{equation}
Even the weak estimate $r\le 2^NC$ gives the second strict inequality. For the first one at the boundary $\delta L=2^N$, it is useful to keep the strict estimate. The comparisons correspond to different weights in Section~\ref{sec:graded}.

\subsection{Comparison with a common half-degree cutoff}
For a direct comparison, retain the low-degree estimate in \cite{Lean},
\ofile{Schanuel/JetBound/Codimension}{\code{JetBound/Codimension}}. Let $m=Md$ and set
\[
 u=2[(2M+2)(N+1)]^{N-1},\quad l=(N+1)u,\quad d=2l .
\]
Write $V$ for the annihilator of $\rho\II_{d,m}$ in $\PP_{q,d}^*$ and $B$ for the space of coefficient functionals supported in degrees at most $l$. Let $T_*=\dim(B\cap V)$. The common-cutoff calculation gives
\[
          T_* S_{N-q}(l)\le S_{N-1}(m+l).
\]
To see this, repeat the proof of Proposition~\ref{prop:truncated} on the smaller space where both the plane degree and the transverse degree are at most $l$. Truncate each restricted output to plane degree $l$. Its rank on the preceding kernel is at most $S_q(l)-T_*$, because $B\cap V$ annihilates that output. The shorter-subword argument still applies after truncation and the lowest-degree witness still survives. Subtract the total test cost from the starting dimension $S_q(l)S_{N-q}(l)$.

Now $S_a(l)\ge u^a$ for $0\le a\le N$ by counting a box of exponents from $0$ to $u-1$. Also $2(m+l+1)^{N-1}\le u^N$ by the choice of $u$. Thus $2T_*\le u^q\le S_q(l)$. Bounding the whole simplex by a box gives the estimate used in \cite{Lean},
\[
       r\le(d+1)^q\le (2N+3)^N u^q\le 2(2N+3)^N C,
\]
where the last step uses $C\ge S_q(l)-T_*$. Keeping the simplex instead gives
\[
        r=S_q(2l)\le 2^q S_q(l)\le 2^{q+1}C\le 2^{N+1}C .
\]
Hence $\delta M>2^{N+2}$ suffices for the first test in \eqref{eq:flatstrict} even with the original common cutoff, in place of $\delta M>4(2N+3)^N$.

\begin{table}[ht]
\centering\small
\caption{Sufficient indices for the flat test at $\delta=1/16$. We choose the least allowed integer in each prescription. The last two rows are rounded.}\label{tab:indices}
\begin{tabular}{@{}lrrrr@{}}
\toprule
Construction & $N$ & $m/d$ & $d$ & $m$\\
\midrule
Common cutoff, box estimate & 2 & 3,137 & 225,936 & 708,761,232\\
Common cutoff, simplex estimate & 2 & 257 & 18,576 & 4,774,032\\
All slices, \eqref{eq:fullschedule} & 2 & 128 & 516 & 66,048\\
Auxiliary degree, Corollary~\ref{cor:aux} & 2 & 64 & 2,056 & 131,584\\
\midrule
All slices, \eqref{eq:fullschedule} & 6 & 2,048 & $4.334\times10^{17}$ & $8.876\times10^{20}$\\
Auxiliary degree, Corollary~\ref{cor:aux} & 6 & 64 & $1.936\times10^{16}$ & $1.239\times10^{18}$\\
\bottomrule
\end{tabular}
\end{table}

At fixed $\delta$ the least admissible choice in \eqref{eq:fullschedule} gives $\log d=\Theta(N^2)$, whereas Corollary~\ref{cor:aux} gives $\log d=\Theta(N\log N)$. In dimension two, however, the smaller ratio $m/d$ in the auxiliary construction costs a larger degree and a larger absolute order. Table~\ref{tab:indices} concerns sufficient indices in an existence argument. It measures neither computational running time nor the cost of producing the arithmetic data.

\section{From a single jet to a contradiction}\label{sec:graded}

The packing argument in Section~\ref{sec:division} gives a sample $v$ at which the moment vector has length at least $r$ times that of its scalar evaluation, where $r=S_q(d)$. We now derive the opposite strict inequality. The relevant codimension is
\[
                      C=C_Q(d,m),\qquad Q=\tau Q_0 .
\]
It counts the directions in the space of moments on the plane that lie outside the last permitted jet. Placing these directions one step above order $m$ gives a quantitative advantage. We first isolate the finite calculation so that the arithmetic requirements can be seen separately.

\subsection{Two choices of weights}
A profile $Z$ in the sense of \cite{Lean},
\ofile{Schanuel/MovingFlags/Profile}{\code{MovingFlags/Profile}},
has weights $w_i$ and two filtrations, called active and dormant. In bases adapted to these filtrations let $u_i$ and $t_i$ denote the corresponding degrees. Step $j$ consists of the span of the basis vectors of degree at most $j$. The bases can differ. For a function $f$ on the allowed integer degrees define
\begin{equation}\label{eq:profile}
             D_f(Z)=\sum_i\big(w_i-f(u_i)-t_i+f(t_i)\big).
\end{equation}
Only the separate lists of degrees matter in this sum. The arithmetic measurement will supply $f$ with $f(0)=0$ and $f(j+1)-f(j)\ge\delta>0$. The following calculation uses less.

Put $b=m+1$. The one-dimensional profile $T_0$ for evaluation at zero has $(w,u,t)=(b,0,b+d)$. For the plane profile $V$ take $C$ active degrees equal to $m+1$ and $r-C$ equal to zero. The two choices for the other degrees, indexed by monomials $T^\alpha$ of degree $|\alpha|\le d$, are
\[
\begin{array}{c|cc}
 & w_\alpha & t_\alpha\\ \hline
 \text{graded}& b+|\alpha|& b+|\alpha|\\
 \text{flat}& b+d & b .
\end{array}
\]
The graded choice allows each monomial its own weight. The flat choice replaces every weight by the largest and every dormant degree by the smallest.

\begin{lemma}\label{lem:prices}
Suppose $f$ is nondecreasing on $\{0,\ldots,b+d\}$ and $f(0)=0$.
Each line below suffices for $D_f(V)<rD_f(T_0)$ with the stated choice.
\begin{align}
 \text{Graded}\quad &f(m+1)\ge\delta(m+1),& dr&<\delta(m+1)C.\label{eq:gradedtest}\\
 \text{Flat}\quad &f(m)\ge\delta m,& 2dr&<\delta mC.\label{eq:flattest}
\end{align}
\end{lemma}
\begin{proof}
The scalar contribution is $D_f(T_0)=f(b+d)-d$. For graded weights the weight and dormant degree cancel in each summand, so
\[
          D_f(V)=\sum_{|\alpha|\le d} f(b+|\alpha|)-Cf(m+1)
                   \le r f(b+d)-Cf(m+1).
\]
For flat weights the difference of the two degrees is $d$, giving
\[
          D_f(V)=r(d+f(b))-Cf(m+1)\le r(d+f(b+d))-Cf(m).
\]
Subtract $rD_f(T_0)$ in each case and use the corresponding strict bound.
\end{proof}

\subsection{Where strictness comes from}
With $d=2N(2L+1)^{N-1}$, $m=2Ld$ and $\delta L\ge 2^N$, the graded test needs only the weak form $r\le 2\binom Nq C$ of the estimate after \eqref{eq:all}. Indeed $C>0$ since $r>0$, and
\[
            dr\le 2d\,2^N C\le\delta m C<\delta(m+1)C .
\]
For the flat test at these same indices the sharper bound $r<2^N C$ instead gives $2dr<2d\,2^N C\le\delta m C$. Corollary~\ref{cor:aux} gives a second choice of indices for the flat test, with $\delta m/d\ge4$ and $C>r/2$. These comparisons separate the choice of degrees from the choice of filtration.

OpenAI's \ofile{Schanuel/JetBound/DegreeSum}{\code{JetBound/DegreeSum}} in \cite{Lean} already uses a single order, a two-step filtration and flat weights. Its \code{sum\_cut} counts rows of degree $m$ and its \code{price\_flat} allows $2d$ per row. Here the two levels are $0,m+1$, so that the whole step through $m$ can be prescribed. In the graded test the allowance drops to $d$ per row. In return, one must control a change of centre in the dormant filtration. The flat test avoids that estimate.

\subsection{The arithmetic comparison}
The following measurement properties are used from \cite{Lean},
\ofile{Schanuel/MovingFlags/Measurement}{\code{MovingFlags/Measurement}}
and \ofile{Schanuel/JetBound/Length}{\code{JetBound/Length}}.
At a fixed sample $v$ write $f=a_v$ and $\mu$ for the measurement, distinct from the product-formula mean. On admissible profiles $Z$ of dimension $s$,
\begin{equation}\label{eq:measurementlength}
       \ell(\mu(Z))=2\big(Rs+D_f(Z)\big).
\end{equation}
Here $R$ is the common radius chosen in Section~\ref{sec:packet}. The same $R,f$ apply to all profiles compared at this sample. An allowed map of profiles increases weights weakly and respects both filtrations up to the prescribed errors. For such a map $A:Z\to Z'$, transposition gives an arrow of states $\mu(Z')\xrightarrow{A^{\rm t}}\mu(Z)$. Hence $\mu(Z)\le F_{A^{\rm t}}\mu(Z')$, where $F$ denotes the maximal forward state in the band. For an inclusion admitting the prescribed active and dormant retractions there is equality. Length is monotone for the order on states. These are inputs from the simultaneous measurement theory.

Here are the maps needed to use these laws. Let $X$ be the profile supplied by the diagram of Section~\ref{sec:packet}. The assertion \code{Specialization.poised} gives weights and dormant degrees $b+|\alpha|$ on ambient monomials, the evaluation column $E_0$ at active step zero, and containment of each active step $j\le m$ in the corresponding jet after the coordinate change $x\mapsto z+\tau x$. The allowed range extends through $b+d$.

For the ambient comparison profile $U$, take as the low active space the inverse image of the order-$m$ jet under this coordinate change on moments. More explicitly, the jet is the annihilator of $\II_{d,m}$ in $\PP_{N,d}^*$, and the change sends $E_x$ to $E_{z+\tau x}$. Give this low space degree zero and a complement degree $m+1$. Give $U$ either choice of weights and dormant degrees above, now in $N$ variables. Pull the active filtration back by the integral moment inclusion $J$ to obtain that of $V$. Since $JE_x=p^d E_{Q_0 x}$, the composite sends $E_x$ to $p^d E_{z+Qx}$. Its inverse image of the jet has codimension $C$ by duality as in Section~\ref{sec:auxiliary}. This proves the claimed count of upper degrees.

The three profile maps are
\[
                 X\xrightarrow{1}U,\qquad
                 V\xrightarrow{J}U,\qquad T_0\xrightarrow{JE_0}X .
\]
The first uses nesting of the jets through step $m$. The last uses $JE_0=p^dE_0$ and the bound $b+d$ on dormant degrees. For the middle map extend an adapted basis of the image first inside the low space and then in the full space. Projection onto the chosen image vectors gives an active retraction. A dormant retraction sends $E_x$ to $p^{-d} E_{x_{\rm piv}}$, since the pivot rows of $Q_0$ form the identity. These retractions need not coincide.

We give the error estimates for the preceding application of
\ofile{Schanuel/MovingFlags/Profile}{\code{Profile.Arrow}}. Write $s_*=\kappa^\gamma$ with $1-\eta<\gamma<1$ as in Section~\ref{sec:packet}. Entries of the integral maps must have size $\kappa^{o(1)}$. When a matrix is written between the two adapted bases, entries that raise a filtration degree must satisfy the following bounds along the ultrafilter.
\[
\begin{array}{lll}
 \text{active} & |x|\le \exp(-c\kappa) &\text{for every fixed }c>0,\\
 \text{dormant} & |x|\le \exp(-cs_*)&\text{for some fixed }c>0 .
\end{array}
\]
The active bases and their inverses may have size $\exp(O(s_*))$, while the dormant ones have subpower size. These conditions, in \ofile{Schanuel/MovingFlags/Germ}{\code{MovingFlags/Germ}} and \ofile{Schanuel/MovingFlags/Profile}{\code{MovingFlags/Profile}} of \cite{Lean}, refer to the physical scale $\kappa$ and the smaller specialization scale $s_*$. The active retraction, the adapted active bases of $U,V$ and their inverse matrices are defined over the coherent field $F$ and satisfy its growth bound. Choose the active basis of $U$ over $K_0=\Q(y,z)$ before extending scalars to $F$. This is possible since the jet is generated over $K_0$ by the columns in the dual calculation of Proposition~\ref{prop:aux}. At the original complex embedding the entries of the first active map that would raise degree vanish. In the coherent embedding these entries are sums of differences of fixed $K_0$-coefficients times fixed complex entries from the original frame. Their size is $O(\exp(-\kappa^{1+\eta}))$, which meets the first bound. The retraction on active spaces is exact in the coherent field. 

The moment inclusion and pivot retraction have subpower growth in $\kappa$ at fixed degree. For flat weights the dormant filtrations of $U,V$ each have a single step. For graded weights use logarithmic frames centred at $z$ and $z_{\rm piv}$ in the original complex embedding. The coordinate map for centre $w$ sends $E_x$ to $\tau^b E_{w+\tau x}$. In these coordinates the two forward affine substitutions have identical linear part and centres differing by $z-Q_0z_{\rm piv}$. The central packet logarithms satisfy the corresponding equality exactly and approximate $z$. Indeed $z-Q_0z_{\rm piv}=(z-L_1)-Q_0(z-L_1)_{\rm piv}$ at the level of sequences. Its entries are bounded by $\kappa^{o(1)}\exp(-\kappa^{1+\eta})$. Substitution in finitely many monomials of fixed degree preserves the second bound by expanding the difference of two products. The reverse projection preserves the centres exactly. This last use of the intermediate scale is the content of the adapted \code{JetBound.Center} and \code{Focus.pull\_graded}.

\begin{proposition}\label{prop:contraprice}
Under the approximation, joint transport and measurement hypotheses of Sections~\ref{sec:packet} and~\ref{sec:division} and the profile laws above, a minimal failure of Theorem~\ref{th:sc} is impossible.
\end{proposition}
\begin{proof}
Use the resulting transverse plane, choose the positive rate and then fix one pair $d,m$ as above before obtaining the diagram. For the sample of \eqref{eq:packstop}, the first two maps give
\[
 Y_v=F_{J^{\rm t}}\mu(X)\le F_{J^{\rm t}}\mu(U)=\mu(V).
\]
For the last map use $\mu(X)\xrightarrow{(JE_0)^{\rm t}}\mu(T_0)$. By the forward image law this factors through $Y_v$ with second map $E_0^{\rm t}$, hence $\mu(T_0)\le F_{E_0^{\rm t}}Y_v$ (the lower comparison in \code{Certificate.length\_lt}). Applying Lemma~\ref{lem:prices} to the measured $f$ and cancelling $2Rr$ in \eqref{eq:measurementlength} gives
\[
       \ell(Y_v)\le\ell(\mu(V))<r\ell(\mu(T_0))
                        \le r\ell(F_{E_0^{\rm t}}Y_v).
\]
This contradicts \eqref{eq:packstop}.
\end{proof}

For each choice of parameters, we compare the two bounds at the sample selected by packing. For the graded and flat comparisons at \eqref{eq:fullschedule}, the Lean proofs use \code{Terminal.impossible} and \code{FlatEnd.impossible}, respectively. For the auxiliary degree, \code{AuxEnd.at\_pair} invokes the latter comparison after choosing $d,m$ at a prescribed rate. In that proof, the estimate for $C$ follows from the slice count \eqref{eq:truncated}. Appendix~\ref{sec:lean} gives the precise correspondence.

\section{What follows from logarithms alone}\label{sec:log}
We return to $k=\kb$, $\LL=\{x:\exp x\in k^\times\}$ and $F=k(\LL)$, the field generated by the logarithms. From here through Section~\ref{sec:matrix} we use only Theorem~\ref{th:logs} as a transcendence input. The algebraic independence problem for logarithms is \cite[Conjecture~3.3]{Wal}. Baker's theorem \cite{Baker} had provided the corresponding linear independence over $k$.

\begin{lemma}[The logarithms in an algebraic extension]\label{lem:intersection}
Let $\lambda=(\lambda_1,\ldots,\lambda_t)$ be a rationally independent tuple in $\LL$, let $V=\Span_{\Q}\{\lambda_i\}$ and let $K_\lambda$ be the algebraic closure of $k(\lambda)$ in $\C$. Then
\begin{equation}\label{eq:inter}
                    \LL\cap K_\lambda=V.
\end{equation}
For $f\in k(X_1,\ldots,X_t)$ one has
\[
  \exp(f(\lambda))\in k
  \quad\Longleftrightarrow\quad
  f=\sum_i c_iX_i\ \text{in the rational function field, with }c_i\in\Q .
\]
\end{lemma}
\begin{proof}
A logarithm outside $V$ extends the independent list. Theorem~\ref{th:logs} makes it transcendental over $k(\lambda)$. Conversely $V\subseteq\LL\cap K_\lambda$. Evaluation at $\lambda$ is injective on the rational function field, proving the second assertion.
\end{proof}

\begin{proposition}[Multiplicative rank]\label{prop:mult}
For $u_1,\ldots,u_m\in K_\lambda$ put
\[
 r=\dim_\Q\big((V+\Span_\Q\{u_1,\ldots,u_m\})/V\big).
\]
The subgroup generated by the classes of $\exp u_j$ in $\C^\times/k^\times$ has rank $r$. Its complete lattice of relations consists of those $a\in\Z^m$ for which $\sum_j a_j u_j\in V$.
\end{proposition}
\begin{proof}
The exponential followed by passage to the quotient has kernel $V$ on $K_\lambda$ by \eqref{eq:inter}. The generated subgroup is therefore isomorphic to the integer span of the classes of the $u_j$ modulo $V$. Tensoring with $\Q$ gives the rank.
\end{proof}

\subsection{Prime logarithms and products}
The family consisting of $\pi$ and the real logarithms of all primes is algebraically independent over $k$ \cite[Corollary~1.3]{SC}. In any rational relation on $i\pi$ and finitely many such logarithms the imaginary part removes $i\pi$. Clearing denominators and exponentiating leaves a multiplicative relation on distinct primes. Unique factorization makes it trivial. Apply Theorem~\ref{th:logs} and rescale the first entry by $1/i$. This proves in particular the independence of $\log 2,\log 3$.

\begin{corollary}[Three exponentials, {\cite[Conjecture~3]{Butler}}]\label{cor:three}
For $a,b,c\in\LL$ and $\gamma\in k^\times$, the equality $ab=\gamma c$ implies $c=0$.
\end{corollary}
\begin{proof}
In a rational basis of the span of $a,b,c$ they are homogeneous linear forms. By Theorem~\ref{th:logs} the equality is a polynomial identity. Its degree-one term is zero, hence $c=0$.
\end{proof}

In particular $\exp(ab/\gamma)$ is transcendental for nonzero $a,b\in\LL$. Taking $(a,b,\gamma)$ equal to $(i\pi,-i\pi,1)$, $(i\pi,\log 2,i)$ and $(\log 2,\log 2,1)$ gives $e^{\pi^2}$, $2^\pi$ and $2^{\log 2}$, respectively. For any nonzero logarithm $a$ of an algebraic number, $\exp(a^2)$ is transcendental. See \cite[discussion following Conjecture~3.5]{Wal} and \cite[pp.~200--201]{Butler}.

\begin{example}[One family, two conclusions]\label{ex:family}
Consider the following family with $p,q$ prime.
\begin{equation}\label{eq:family}
 e^{\pi^2},\qquad p^{\pi^n}\ (n\ge1),\qquad p^{\log q}\ (p\le q).
\end{equation}
Every product of integer powers of distinct members with at least one nonzero exponent is transcendental. To see this, introduce $X_0$ for $i\pi$ and $X_p$ for each prime logarithm used in a finite product. The corresponding exponents are
\[
             -X_0^2,\qquad (-i)^n X_0^n X_p,\qquad X_pX_q .
\]
They are distinct monomials up to nonzero algebraic scalars, all of degree at least two. No nontrivial integer combination is rational linear. Lemma~\ref{lem:intersection} proves the assertion. For the historical question concerning $2^{\pi^n}$ see \cite[slide~66]{Delhi}. Ordering $p\le q$ removes the duplication $p^{\log q}=q^{\log p}$. Theorem~\ref{th:second} below gives the stronger conclusion of joint algebraic independence.

The same test applies to quotients. For instance $\exp(1/\pi)$ and $\exp(\log 2/\log 3)$ are transcendental since $i/X_0$ and $X_2/X_3$ are not rational linear forms.
\end{example}

\subsection{Four and five exponentials}
For $R=\Q$ or $k$, an $R$-independent pair means linear independence over $R$. Write $\LLt=k+\Span_k\LL$. We adapt the determinant argument of OpenAI \cite[Corollary~1.3]{SC}, retaining rational linear coefficients even when the constant terms are algebraic. Compare Roy \cite{Roy}.

\begin{lemma}\label{lem:det}
Let $(x_1,x_2)$ and $(y_1,y_2)$ be $R$-independent pairs. Suppose the four products $x_i y_j$ can be written
\[
         x_i y_j=\beta_{ij}+L_{ij}(\lambda),\qquad
         \beta_{ij}\in k,
\]
where $\lambda$ is as in Lemma~\ref{lem:intersection} and each $L_{ij}$ is a homogeneous linear form over $R$. All four forms vanish.
\end{lemma}
\begin{proof}
Set $P_{ij}=\beta_{ij}+L_{ij}$. All four polynomials are nonzero. The determinant vanishes on evaluation, hence $P_{11}P_{22}=P_{12}P_{21}$ in $k[X]$. If some entry is nonconstant, permute rows and columns to make it $P_{11}$. This linear polynomial is prime, so it divides $P_{12}$ or $P_{21}$. The quotient is constant by degree and belongs to $R$ by comparing a nonzero degree-one coefficient. Evaluation puts either $y_2/y_1$ or $x_2/x_1$ in $R$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:four}
The following exponential assertions hold.
\begin{enumerate}
\item \emph{Ordinary four.} For two $\Q$-independent pairs, at least one of the four numbers $\exp(x_i y_j)$ is transcendental.
\item \emph{Sharp four.} For two $\Q$-independent pairs and $\beta_{ij}\in k$, if all $\exp(x_i y_j-\beta_{ij})$ are algebraic then $x_i y_j=\beta_{ij}$ for every $i,j$.
\item \emph{Strong four.} For two $k$-independent pairs at least one $x_i y_j$ lies outside $\LLt$.
\item \emph{Five with algebraic shifts.} Assume all four shifted exponentials in part 2 are algebraic under its hypotheses. Suppose also that $\gamma_1\in k^\times$, $\gamma_2\in k$ and $\exp(\gamma_1x_1/x_2-\gamma_2)$ is algebraic. Then all five exponents vanish.
\end{enumerate}
\end{corollary}
\begin{proof}
For part 2 choose a rational basis of the four differences and use Lemma~\ref{lem:det} with $R=\Q$. Setting all shifts to zero gives part 1 since the products are nonzero. In part 3 simultaneous membership in $\LLt$ gives the representations with $R=k$ by choosing a rational basis of the finitely many logarithms used. The lemma makes all products algebraic, so $x_1/x_2\in k$, impossible. In part 4, part 2 makes $x_1/x_2=\beta_{11}/\beta_{21}$ algebraic. The fifth exponent is then in $k\cap\LL=\{0\}$ by Theorem~\ref{th:logs}.
\end{proof}

The ordinary, strong and five-exponential statements are \cite[Conjectures~3.7, 3.4 and 3.5]{Wal}, respectively. For the sharp formulation see \cite[pp.~8--9]{Vienna}. The hypotheses on the coefficient fields in parts 2 and 3 differ.

\subsection{An application to the divisor sum}
The next consequence takes the four exponentials statement into an apparently unrelated problem raised by Alaoglu and Erd\H{o}s \cite[p.~455]{AE}. Let $\sigma(n)=\sum_{d\mid n}d$. A positive integer is \emph{colossally abundant} if, among positive integers, it maximizes $f_t(n)=\sigma(n)/n^{1+t}$ for some $t>0$. We permit ties.

\begin{corollary}[Alaoglu--Erd\H{o}s]\label{cor:ae}
The quotient of two consecutive colossally abundant numbers, larger over smaller, is prime.
\end{corollary}
\begin{proof}
First let $p\ne q$ be primes. If $p^t,q^t$ are both algebraic, then $t\in\Q$ by Corollary~\ref{cor:four} applied to $(\log p,\log q)$ and $(1,t)$. If $p^t$ is also rational, writing $t=a/b$ in lowest terms and taking the $p$-adic valuation of $(p^t)^b=p^a$ gives $b=1$.

The function $f_t$ is multiplicative. At the prime $p$ the gain from increasing the exponent from $a-1$ to $a$, for $a\ge1$, is
\[
 \frac{f_t(p^a)}{f_t(p^{a-1})}
     =p^{-t}\left(1+\frac{p-1}{p(p^a-1)}\right).
\]
It decreases strictly in $a$. The maximizing exponent increases by one as $t$ decreases through a value at which this gain is one. Such a threshold has $p^t$ rational and strictly between $1$ and $2$. Two distinct primes cannot have the same threshold by the preceding paragraph, since then $t$ would be a positive integer.

Above any $t_0>0$ there are finitely many thresholds. Indeed $p^{t_0}\le1+1/p$ bounds $p$, and for fixed $p$ the expression in parentheses decreases to $1$. Thus only finitely many local choices matter at any $t>0$. Starting with the maximizer $1$ for large $t$, successive thresholds multiply the maximizer by a single prime. At a threshold the two neighboring choices are precisely the tied maximizers. This gives the asserted ordering.
\end{proof}

\section{Matrices of logarithms}\label{sec:matrix}
The same evaluation principle gives the complex forms of the structural rank and matrix coefficient statements in \cite[Conjectures~1.1 and 1.2]{DK}. The implication between them is \cite[Theorem~2.1]{DK}. For the rational changes of basis we follow the argument attributed to Roy in \cite[proof of Theorem~2.2]{DK}.

\begin{proposition}\label{prop:rank}
Let $M$ be a matrix with entries in $\LL$. Choose a rational basis $\lambda_1,\ldots,\lambda_t$ of the span of its entries and write $M=\sum_i\lambda_i A_i$ with rational matrices $A_i$. Then
\[
    \rk_{\C} M=\rk_{\Q(X)}\sum_i X_iA_i.
\]
If $M$ is square of size $b$ and rank $r<b$, rational invertible row and column operations make its lower right $(b-r)\times(b-r)$ block zero. In particular $u^{\rm t} Mv=0$ for some nonzero rational column vectors $u,v$.
\end{proposition}
\begin{proof}
Every minor is a polynomial in the $X_i$. Theorem~\ref{th:logs} makes its vanishing equivalent to vanishing after substitution. Choose a rational specialization $A$ of rank $r$ by avoiding the zero set of a nonzero $r$-minor over the infinite field $\Q$. The case $r=0$ is immediate. Apply rational row and column operations simultaneously to $A$ and the $A_i$ so that $A=\operatorname{diag}(I_r,0)$. Every $(r+1)$-minor of $A+t'A_i$ vanishes identically in $t'$. Add one lower row and one right column to the leading $r$ rows and columns. The linear coefficient of the resulting determinant is exactly the corresponding lower right entry of $A_i$. Thus the whole block is zero in every $A_i$, hence in the transformed $M$.
\end{proof}

\begin{proposition}[Roy, {\cite[Conjecture~2.6]{Roy}}]\label{prop:roy}
For a $4\times4$ skew-symmetric matrix $M$ with entries in $\LL$ and rank at most two, either the rows are dependent over $\Q$ or the complex column space contains a nonzero rational vector.
\end{proposition}
\begin{proof}
Suppose $M\ne0$ and use the notation of Proposition~\ref{prop:rank}. Each $A_i$ is skew-symmetric, and every rational combination has rank at most two. Identify $u\wedge v$ with $uv^{\rm t}-vu^{\rm t}$. Every nonzero $A_i$ is decomposable over $\Q$ by the normal form for alternating matrices. Let $P_i$ be its rational column plane. The bivector of $A_i+A_j$ has square zero under the exterior product. Expanding gives $A_i\wedge A_j=0$, so every two planes meet in at least a line.

If all planes lie in a rational hyperplane, a nonzero rational covector annihilates $M$ on the left. Otherwise take distinct $P_1,P_2$ and put $D=P_1+P_2$, $\ell=P_1\cap P_2$. Every plane outside $D$ meets $D$ in a line, necessarily $\ell$ since it meets both $P_1$ and $P_2$. A plane inside $D$ must meet one outside and hence also contains $\ell$. Choose $0\ne u\in\ell$ rational. Each $A_i=u\wedge v_i$ for some rational $v_i$, so $M=u\wedge\sum_i\lambda_i v_i$. As $M\ne0$, its column space contains $u$.
\end{proof}

This is the alternative in \cite[Conjecture~3.6]{Wal}. Together with Theorem~\ref{th:logs} and Corollary~\ref{cor:four} it covers the statements numbered 3.3 through 3.7 there. The implications from the logarithm conjecture are discussed in \cite[\S3.1]{Wal}. Our purpose is to make the deductions explicit.

\section{A second input for the numbers \texorpdfstring{$e$ and $\pi$}{e and pi}}\label{sec:exp}
It is useful to isolate another arithmetic theorem. This section gives the route available in the full OpenAI Lean sources, separate from the argument of Sections~\ref{sec:sheet}--\ref{sec:transfer}.

\begin{inputthm}[OpenAI, exponentials over logarithms]\label{in:exp}
For $0\ne\beta\in k$, the number $\exp\beta$ is transcendental over the field $F=k(\LL)$.
\end{inputthm}
\noindent
The exact statement is
\ofile{Exponential/Numerical/OverLog}{\code{Exponential.ExpOverLog}} in \cite{Lean}. Its proof is
\ofile{Proofs/ExponentialAndLogarithmIndependence}{\code{ExpOverLog.assembled}} in the full source. It uses Kummer theory and a separate exponential estimate. The two steps concerning the moving sheets above do not enter that assembly. For a derivation using the full Schanuel bound instead, see Section~\ref{sec:full}.

\begin{proposition}\label{prop:e}
For every $0\ne\beta\in k$, $e^\beta$ together with $\pi$ and the logarithms of all primes form an algebraically independent family over $k$. In particular $e,\pi$ are algebraically independent, as are $e+\pi,e\pi$.
\end{proposition}
\begin{proof}
The prime logarithms and $\pi$ lie in $F$ and are algebraically independent by Section~\ref{sec:log}. Adjoin $e^\beta$ by Arithmetic input~\ref{in:exp}. Take $\beta=1$. The numbers $e,\pi$ are roots of $T^2-(e+\pi)T+e\pi$, so the field generated by their sum and product has the same transcendence degree, namely two.
\end{proof}

\begin{proposition}\label{prop:powers}
Let $a_1,\ldots,a_m\in F$ be rationally independent and $0\ne\beta\in k$. Then $\exp(a_j e^\beta)$ are multiplicatively independent modulo $k^\times$. In particular, for distinct primes $p_1,\ldots,p_r$ and integers $n_0,\ldots,n_r$ not all zero, the following number is transcendental.
\[
                     (e^e)^{n_0}\prod_{j=1}^r(p_j^e)^{n_j}.
\]
\end{proposition}
\begin{proof}
For a nonzero integer combination $a$ of the $a_j$, algebraicity of $\exp(a e^\beta)$ would put $a e^\beta$ in $\LL\subset F$. Division by $a$ contradicts Arithmetic input~\ref{in:exp}. Use $\beta=1$ and $1,\log p_1,\ldots,\log p_r$, which are rationally independent by Theorem~\ref{th:logs} and unique factorization.
\end{proof}

In particular both $e^e$ and $2^e$ are transcendental. For example, if $2^e$ were algebraic, $e\log 2$ would itself be a logarithm of an algebraic number. Dividing by $\log 2$ would put $e$ in $F$. The pair, sum and product conclusions, and the case of the prime $2$ in Proposition~\ref{prop:powers}, occur in OpenAI's
\ofile{Proofs/EulerPi}{\code{Proofs.EulerPi}} and
\ofile{Proofs/ExponentialPowers}{\code{Proofs.ExponentialPowers}} \cite{Lean}. Multiplicative independence here alone would not justify a claim of algebraic independence.

\section{What the full bound adds}\label{sec:full}
\subsection{A second rank formula}
We now return to the data of Proposition~\ref{prop:mult}. The arithmetic hypothesis for this section is Theorem~\ref{th:sc}.
\begin{theorem}\label{th:second}
With $\lambda,V,K_\lambda,u_1,\ldots,u_m,r$ as in Proposition~\ref{prop:mult},
\begin{equation}\label{eq:second}
          \trdeg_{K_\lambda} K_\lambda(\exp u_1,\ldots,\exp u_m)=r.
\end{equation}
In particular representatives of a basis modulo $V$ have algebraically independent exponentials over $K_\lambda$.
\end{theorem}
\begin{proof}
Reorder so that $u_1,\ldots,u_r$ represent a basis in the quotient. The tuple $\lambda,u_1,\ldots,u_r$ is rationally independent. Its first $t$ exponentials are algebraic and every argument belongs to $K_\lambda$, a field of transcendence degree $t$ over $k$. Theorem~\ref{th:sc} gives at least $t+r$ for the transcendence degree of the field of arguments and exponentials over $k$. Hence the $r$ remaining exponentials are independent over $K_\lambda$. For $j>r$, clearing denominators expresses a positive integer power of $\exp u_j$ as an algebraic number times an integer-power product of these $r$ exponentials.
\end{proof}

A nonzero $\beta\in k$ does not belong to $V$ by \eqref{eq:inter} and $\LL\cap k=\{0\}$. Taking $u_1=\beta$ proves transcendence over each $K_\lambda$. Each putative polynomial over $F$ would involve only finitely many logarithms, which are covered by choosing a rational basis. This recovers Arithmetic input~\ref{in:exp} from the full theorem.

\begin{corollary}\label{cor:family}
The family \eqref{eq:family}, together with $\pi$ and all prime logarithms, is algebraically independent over $k$. In particular $\pi,\log 2,2^\pi$ are algebraically independent, as in \cite[following Corollary~1.2]{SC}.
\end{corollary}
\begin{proof}
Take a finite subfamily, adjoining any missing logarithms used to define it. The monomial calculation of Example~\ref{ex:family} proves independence of the exponents modulo $V$. Apply Theorem~\ref{th:second} and then Theorem~\ref{th:logs}, rescaling $i\pi$ by $1/i$.
\end{proof}

\begin{corollary}[Gel'fond and Schneider, {\cite[Conjectures~3.8--3.10]{Wal}}]
Let $\alpha\in k^\times$, choose a nonzero logarithm $a$ of $\alpha$, and let $\beta$ be algebraic of degree $b\ge2$ over $\Q$. With $\alpha^u=\exp(au)$, the $b$ numbers
\[
              a,\quad \alpha^{\beta},\quad \alpha^{\beta^2},\quad
                        \ldots,\quad \alpha^{\beta^{b-1}}
\]
are algebraically independent over $k$.
\end{corollary}
\begin{proof}
Use $\lambda=(a)$ and the $b-1$ exponents $a\beta^j$ for $1\le j<b$. Their independence modulo $\Q a$ follows by division by $a$ and the degree of $\beta$. Theorem~\ref{th:second} gives the claim since $a$ is transcendental.
\end{proof}

\subsection{Seventeen constants in three steps}
Ribenboim \cite[pp.~323--326]{Rib} and Kirby \cite[p.~974]{Kirby} record the following implication of Schanuel. OpenAI \cite[Corollary~1.2]{SC} gives the five-constant subfamily $e,\pi,\log\pi,e^\pi,\pi^e$. We include the larger list to make the independence checks explicit. For $x>0$ all powers below mean $x^z=\exp(z\log x)$.
\begin{corollary}\label{cor:seventeen}
Set $a=\log 2$, $b=\log 3$, $c=\log\pi$, $f=\log a$. The following seventeen numbers are algebraically independent over $k$.
\[
 \begin{gathered}
 e,\ \pi,\ a,\ b,\ c,\ f,\\
 e^\pi,\ e^e,\ \pi^e,\ \pi^\pi,\ 2^\pi,\ 2^e,\
 2^i,\ e^i,\ \pi^i,\ a^b,\ 2^{\sqrt2}.
 \end{gathered}
\]
\end{corollary}
\begin{proof}
First apply \eqref{eq:sc} to $1,i\pi,a,b$. Their independence follows by the imaginary part and independence of $1,a,b$. This proves algebraic independence of $e,\pi,a,b$.

Next append $c,f$. In a rational relation remove the imaginary term and clear denominators. Exponentiation gives
\[
                     e^u2^v3^w\pi^x a^y=1
                 \qquad(u,v,w,x,y\in\Z).
\]
Independence of $e,\pi,a$ forces $u=x=y=0$, and unique factorization gives $v=w=0$. The exponentials of $c,f$ are $\pi,a$. Applying \eqref{eq:sc} again gives independence of the six numbers in the first row.

Finally append the eleven arguments
\[
               \pi,\ e,\ ec,\ \pi c,\ \pi a,\ ea,\ ia,\ i,\ ic,\ bf,\ \sqrt2\,a .
\]
In a rational relation, group coefficients of distinct monomials in the first six numbers. Each coefficient is zero by their algebraic independence. The only groups with more than one coefficient have multipliers $1,i$ or $1,i,\sqrt2$, which are rationally independent. Thus the full list of arguments has rational rank seventeen. The field over $k$ of the arguments and their exponentials is generated by exactly the displayed list of constants. The result follows.
\end{proof}

\subsection{Two consequences using additional theorems}
These deductions, also given in \cite[\S1]{SC}, illustrate where results from other subjects enter.

\begin{corollary}[Iterated fields]
Let $E_0=L_0=k$. Inductively let $E_{j+1}$ be the algebraic closure in $\C$ of $E_j(\exp E_j)$ and $L_{j+1}$ that of $L_j(\{z:\exp z\in L_j^\times\})$. Then $E_\infty=\bigcup_j E_j$ and $L_\infty=\bigcup_j L_j$ are linearly disjoint over $k$. In particular $\pi\notin E_\infty$ and $e\notin L_\infty$.
\end{corollary}
\begin{proof}
Theorem~\ref{th:sc} supplies the hypothesis of Cheng et al.\ \cite[Theorem~1]{Cheng}, giving linear disjointness. Thus the intersection is $k$. Since $i\pi$ is a logarithm of $-1$ and $e=\exp 1$, the two exclusions follow from transcendence.
\end{proof}

\begin{corollary}[Tarski's exponential function problem]
The first-order theory of the ordered real field with exponentiation is decidable.
\end{corollary}
\begin{proof}
Restrict \eqref{eq:sc} to real tuples and apply the reduction of Macintyre and Wilkie \cite{MW}. More explicitly, under real Schanuel, Berarducci and Gallinaro \cite[Theorem~14.4]{BG} give a complete axiomatization by the ordered field axioms, definable completeness and the conditions $\exp'=\exp$, $\exp(0)=1$. The derivative condition is first-order by its limit definition. Enumerate formulas $\varphi(x,\bar y)$ in the finite language and universally quantify the parameter variables $\bar y$ in the corresponding supremum axioms. The real structure is a model, so simultaneous proof searches for a sentence and its negation terminate with exactly one answer.
\end{proof}

\appendix
\section{Formal scope and attribution}\label{sec:lean}
The accompanying software \cite{Cheung} adapts the Lean development \cite{Lean}. The table compares the arguments at the points where the deductions differ. References to the original files use the revision in \cite{Lean}. Files in \code{Affine} belong to the accompanying software.

\subsection*{Comparison of the two deductions}
\begin{center}
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.19\linewidth}>{\raggedright\arraybackslash}p{.346\linewidth}>{\raggedright\arraybackslash}p{.39\linewidth}@{}}
\toprule
Step & Starting point & Change made here \\
\midrule
Local geometry &
\cite[\S\S5--7]{SC} controls the order of contact to obtain containment of a subgroup germ. &
Lemma~\ref{lem:jet} counts in $h-1$ variables under failure of tangency. Proposition~\ref{prop:transfer} uses incidence along a sheet.\\[5pt]
Differential obstruction &
\cite[\S2]{SC} excludes rational translation directions. The Lean condition involves planes over extension fields. &
Project before taking the trace. The zero plane gives the dimension and one linear projection suffices for descent.\\[5pt]
Approximation &
\cite{Lean} supplies arbitrary precisions and scale thresholds, then extracts recurring pivots. &
Request just a diagonal sequence of precisions and thresholds. Keep all packet returns at each scale.\\[5pt]
Measurement &
A general system is available for a range of plans. Its use already ends with one diagram. &
Keep the half-rate from the scalar bound and require the simultaneous data for one chosen diagram.\\[5pt]
Evaluation &
The matching argument in \cite{Lean} obtains a permutation after division. &
Bound the additive defect of the division map and use only a right inverse up to thin error.\\[5pt]
Jet count &
A common half-degree truncation gives a codimension bound. &
Use the degree available on each slice, or differentiate one auxiliary polynomial and take its multiples.\\[5pt]
Weights &
A two-step filtration and a single order already occur in \cite{Lean}. &
Use degrees $0,m+1$ and a graded comparison. A strict count also permits flat weights.\\
\bottomrule
\end{tabular}
\end{center}
These comparisons concern the stated deductions. The arithmetic existence theorems, common transport and measurement laws are retained. No improvement of their general forms is asserted.

\subsection*{How to read the formal result}
The analytic deduction uses the mean bound of \cite[Proposition~6.1]{SC} in Arithmetic input~\ref{in:sheets} and combines Propositions~\ref{prop:tangent} and~\ref{prop:transfer}. The arithmetic deduction combines \eqref{eq:packstop} with the opposite strict inequality in Proposition~\ref{prop:contraprice}. The three formal proofs discussed below implement the arithmetic deduction.

\subsection*{Original development}
In \cite{Lean} the namespace prefix is \code{OAI.NumberTheory.Transcendence}. The declarations
\ofile{Proofs/ExponentialAndLogarithmIndependence}{\code{Exponential.LogAI.assembled}} and
\ofile{Proofs/ExponentialAndLogarithmIndependence}{\code{Exponential.ExpOverLog.assembled}}
supply the inputs in Sections~\ref{sec:log} and~\ref{sec:exp}. The source files
\ofile{Proofs/EulerPi}{\code{Proofs/EulerPi}},
\ofile{Proofs/ExponentialPowers}{\code{Proofs/ExponentialPowers}} and
\ofile{MixedTate/Four}{\code{MixedTate/Four}} contain separate proofs concerning constants and four exponentials. See also the \href{https://github.com/openai/math/blob/\pin/lean/docs/382.md}{catalogue of formal statements}. These attributions apply to the full upstream development.

For example, \code{Exponential.ExpExpProduct.assembled} concerns the two bases $e$ and $2$. It gives the case of a single prime $p_1=2$ in Proposition~\ref{prop:powers}. The general statement there has a short proof by the same field argument, but the displayed Lean declaration is more specific. Similarly the separate four exponentials results in the upstream library do not certify the shifted assertions in Corollary~\ref{cor:four}.

\subsection*{Three formal deductions}
The release \cite{Cheung} retains the arithmetic and geometric inputs of OpenAI, including the logarithm theorem, the approximation packets and the simultaneous measurements. It omits the upstream final proof module. The \releasefile{upstream/ORIGIN.md}{source notes} and \releasefile{upstream/sources.csv}{file inventory} identify the material adapted from \cite{Lean}. Of the 1,880 Lean files under \code{upstream/OAI}, 1,830 agree byte for byte with the pinned sources, 47 are adaptations or extracts and three are additional counting modules. The remaining files checked by Lean are the arithmetic assembly and 83 modules under \code{Affine}.

In \releasefile{Affine/Finish.lean}{\code{Affine/Finish.lean}}, the following declarations have prefix \code{Schanuel.Affine}. Each row proves the inequality for rationally independent tuples and the corresponding independence of the forms $w(u_i)$.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Comparison & Schanuel's inequality & Differential independence\\
\midrule
Graded, \eqref{eq:fullschedule} &
\releasefile{Affine/Terminal.lean}{\code{via\_terminal}} & \code{terminal\_differential}\\
Flat, \eqref{eq:fullschedule} &
\releasefile{Affine/FlatEnd.lean}{\code{via\_flat}} & \code{flat\_differential}\\
Flat, Corollary~\ref{cor:aux} &
\releasefile{Affine/AuxEnd.lean}{\code{via\_aux}} & \code{aux\_differential}\\
\bottomrule
\end{tabular}
\end{center}
The middle column proves \ofile{Schanuel/Statement}{\code{OAI.NumberTheory.Transcendence.Schanuel.Conjecture}}.
The last column proves \releasefile{Affine/Core.lean}{\code{Schanuel.DifferentialStatement}}. For arbitrary tuples, \code{rank\_bound} and \code{discrepancy\_rank} in \code{Schanuel.Affine} give the outer inequality and the equality in \eqref{eq:sc}. The declarations \code{log\_independence} and \code{schanuel\_for\_logs} in \releasefile{Affine/Logarithms.lean}{\code{Schanuel.Logarithms}} treat the algebraic endpoint.

\subsection*{Locating the arguments}
The following table omits the prefix \code{Schanuel} for local declarations and \code{OAI.NumberTheory.Transcendence.Schanuel} for declarations in the OpenAI namespace. Links point to the files used in the release.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Step & Declaration \\
\midrule
Integral direction & \releasefile{Affine/Orders.lean}{\code{ConstantPlane.integral}}\\
Descent and zero plane & \releasefile{Affine/Transfer.lean}{\code{Direction.descend\_plane}}, \releasefile{Affine/DirectLocal.lean}{\code{Direct.constants}}\\
Pivot subsequence & \releasefile{upstream/OAI/NumberTheory/Transcendence/Schanuel/Approximation/Packets.lean}{\code{Approximation.Sparse.sequence}}\\
Chosen diagram & \releasefile{upstream/ArithmeticAssembly.lean}{\code{Specialization.SelectedDiagram.holds}}\\
Prescribed rate & \releasefile{upstream/ArithmeticAssembly.lean}{\code{Specialization.AtRate.holds}}\\
Division & \releasefile{upstream/OAI/NumberTheory/Transcendence/Schanuel/MomentPacking/Matching.lean}{\code{MomentPacking.section\_iAct}}\\
One-sided comparison & \releasefile{upstream/OAI/NumberTheory/Transcendence/Schanuel/MomentPacking/Packing.lean}{\code{MomentPacking.length\_of\_section}}\\
Choice of sample & \releasefile{upstream/OAI/NumberTheory/Transcendence/Schanuel/MomentPacking/Packing.lean}{\code{MomentPacking.probe}}\\
Two active levels & \releasefile{Affine/TerminalFrame.lean}{\code{JetBound.terminal\_frame}}\\
Graded comparison & \releasefile{Affine/TerminalCount.lean}{\code{Specialization.TerminalSize.excess}}, \releasefile{Affine/TerminalPrice.lean}{\code{Terminal.price}}\\
Flat comparison & \releasefile{Affine/FlatMargin.lean}{\code{FlatMargin.gap}}, \releasefile{Affine/FlatEnd.lean}{\code{FlatEnd.impossible}}\\
Auxiliary cutoff & \releasefile{Affine/AuxEstimate.lean}{\code{AuxEstimate.lower}}, \releasefile{Affine/AuxEnd.lean}{\code{AuxEnd.at\_pair}}\\
\bottomrule
\end{tabular}
\end{center}

For example, follow \code{via\_aux} backwards. The exclusion in \code{AuxEnd} fixes the rate and chooses a pair $(d,m)$ by \code{AuxEstimate.schedule}. The transverse bound gives $C>r/2$ and hence $2dr<\delta mC$. The call to \code{FlatEnd.impossible} compares \code{MomentPacking.probe} with \code{Certificate.length\_lt} on the same measured sample. The contradiction eliminates the moving case. Finally \code{Direct.differential} and \code{schanuel\_of\_differential} give the two assertions.

\subsection*{Scope of verification}
The formal division argument needs thin error sets. The explicit five-value estimate in Lemma~\ref{lem:divcarry} is a separate calculation. The formal auxiliary argument uses \eqref{eq:truncated} and the second proof of Proposition~\ref{prop:aux}. The direct construction of a polynomial and its multiples is an alternative proof on paper.

The software also treats particular sheet models. For example, \code{selected71} retains its transfer hypotheses and \code{sharp71} requires a joint identification of local ideals. The general mean order bound in \cite[Proposition~7.1]{Periods} is distinct from our finite Proposition~\ref{prop:aux}. The verification covers neither that general bound in isolation nor the entire analytic deduction in Sections~\ref{sec:sheet}--\ref{sec:transfer}. The integrated sources use the logarithm theorem and omit the separate assembly for Arithmetic input~\ref{in:exp}. The applications in Sections~\ref{sec:log}--\ref{sec:full} are mathematical deductions, with specific upstream formalizations identified above.

\subsection*{Reproducibility}
The software and the evidence for the full verification are archived together in \cite{Cheung} at \href{https://doi.org/10.5281/zenodo.25389567}{\texttt{doi:10.5281/zenodo.25389567}}. The software tag \href{https://github.com/tech-esg-i/schanuel/tree/v1.0.0}{\code{v1.0.0}} identifies the following commit. The build uses Lean 4.34.1 and the indicated Mathlib revision.
\begin{center}
\small
\begin{tabular}{@{}ll@{}}
Software & \href{https://github.com/tech-esg-i/schanuel/commit/\releasecommit}{\texttt{\releasecommit}}\\
Mathlib & \href{https://github.com/leanprover-community/mathlib4/tree/d13f23b723b8a846827a245b89c10fc7d3f11612}{\texttt{d13f23b723b8a846827a245b89c10fc7d3f11612}}\\
\end{tabular}
\end{center}
The SHA-256 digests below identify the two Zenodo downloads and the manifest inside the source archive. The source digest is specific to the ZIP stored at Zenodo.
\begin{center}
\begin{tabular}{@{}l@{}}
\toprule
\small\texttt{schanuel-1.0.0.zip}\\
\footnotesize\texttt{ecba595732b91c23a1f01731026de1883832e06815e74f861b91390fe004f818}\\[4pt]
\small\texttt{schanuel-results-20261218T124248Z-810575.zip}\\
\footnotesize\texttt{2e22539a41a3a0b8a7fd624ca27a4e146ab3b42bacea429bb8a7dd6355a770ad}\\[4pt]
\small\texttt{SHA256SUMS}\\
\footnotesize\texttt{7dba996e461f98c695bb279913386d06b2fad45b5604b027001b440b2ef9d062}\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Fresh proof check.}
From the directory containing both downloads, use an x86-64 Linux system with Bash, Docker, Python~3, GNU coreutils and \code{unzip}. The first build fetches the toolchain and dependencies. The proof run uses the installed Mathlib objects with networking disabled and an empty project cache.
{\small
\begin{verbatim}
unzip schanuel-1.0.0.zip
cd schanuel
bash verify.sh
\end{verbatim}
}
\noindent
The default command uses \code{sudo docker}. Users with direct Docker access can set the environment variable \code{SCHANUEL\_DOCKER} to \code{docker}. The \releasefile{tools/results.md}{verification guide} describes each check.

\smallskip\noindent\emph{Archived evidence.}
From inside the extracted \code{schanuel} directory, the following command checks the archived records against the source tree without compiling Lean.
{\small
\begin{verbatim}
RESULT=../schanuel-results-20261218T124248Z-810575.zip
python3 -B tools/verify_results.py "$RESULT" --source . \
    --target full --require-replay --require-fresh
\end{verbatim}
}
\noindent
The archived run passed all 1,964 project modules with no project cache reuse and no warnings. All 967 requested axiom reports used only \code{propext}, \code{Classical.choice} and \code{Quot.sound}. Kernel replay covered 133 modules, comprising the 83 local modules, the assembly and 49 selected modules in the OpenAI namespace. The dependency check traced 27 roots in the compiled declarations.

An axiom report alone cannot show whether a proof invokes a theorem it seeks to replace. In particular, the \releasefile{tools/TraceProject.lean}{dependency check} rules out importing \code{Conjecture.holds}, the final proof in the upstream Schanuel namespace. It also verifies the absence of two intermediate results in that namespace, \code{NoCounterexample.holds} and \code{ArithmeticPlane.NoApproxData.holds}. Modules used only for comparisons contribute to the project total. For example, the trace from \code{via\_aux} reaches 49,931 project declarations in 1,587 modules, as recorded in \code{route\_comparison.csv}.
\subsection*{Disclosure}
OpenAI's ChatGPT assisted with mathematical exploration, drafting, checking arguments and developing the integrated Lean sources.


\clearpage
\begin{thebibliography}{99}
\setlength{\itemsep}{3pt}
\raggedright
\bibitem{AE}
L.~Alaoglu and P.~Erd\H{o}s,
\href{https://www.renyi.hu/~p_erdos/1944-03.pdf}{\emph{On highly composite and similar numbers}},
Trans. Amer. Math. Soc. \textbf{56} (1944), 448--469.

\bibitem{Ax}
J.~Ax, \href{https://doi.org/10.2307/1970774}{\emph{On Schanuel's conjectures}},
Ann. of Math. (2) \textbf{93} (1971), 252--268.

\bibitem{Baker}
A.~Baker, \href{https://doi.org/10.1112/S0025579300003971}{\emph{Linear forms in the logarithms of algebraic numbers}},
Mathematika \textbf{13} (1966), 204--216.

\bibitem{BG}
A.~Berarducci and F.~Gallinaro, \emph{On the elementary theory of the real exponential field},
\href{https://arxiv.org/abs/2603.08365v3}{arXiv:2603.08365v3}, 2026.

\bibitem{Butler}
L.~A.~Butler, \href{https://doi.org/10.1007/s11139-015-9728-2}{\emph{A Diophantine approach to the three and four exponentials conjectures}},
Ramanujan J. \textbf{42} (2017), 199--221.

\bibitem{Cheung}
K.~Cheung, \emph{Schanuel's conjecture in Lean: Tangent spaces and logarithmic jets},
version 1.0.0, software and verification records, Zenodo, December 18, 2026.
\href{https://doi.org/10.5281/zenodo.25389567}{\texttt{doi:10.5281/zenodo.25389567}}.
Source repository \href{https://github.com/tech-esg-i/schanuel/tree/v1.0.0}{\texttt{github.com/tech-esg-i/schanuel}}.

\bibitem{Cheng}
C.~Cheng, B.~Dietel, M.~Herblot, J.~Huang, H.~Krieger, D.~Marques, J.~Mason, M.~Mereb and S.~R.~Wilson,
\href{https://doi.org/10.1016/j.jnt.2008.10.018}{\emph{Some consequences of Schanuel's conjecture}},
J. Number Theory \textbf{129} (2009), 1464--1467. Numbering as in \href{https://arxiv.org/abs/0804.3550v2}{arXiv:0804.3550v2}.

\bibitem{DK}
S.~Dasgupta and M.~Kakde, \href{https://doi.org/10.1016/j.aim.2025.110753}{\emph{Ranks of matrices of logarithms of algebraic numbers II. The matrix coefficient conjecture}},
Adv. Math. \textbf{487} (2026), 110753. Numbering as in \href{https://arxiv.org/abs/2408.08178}{arXiv:2408.08178}.

\bibitem{Kirby}
J.~Kirby, \href{https://msp.org/ant/2013/7-4/ant-v7-n4-p07-p.pdf}{\emph{Finitely presented exponential fields}},
Algebra Number Theory \textbf{7} (2013), 943--980.

\bibitem{Lang}
S.~Lang, \emph{Introduction to Transcendental Numbers}, Addison-Wesley, Reading, MA, 1966.

\bibitem{MW}
A.~Macintyre and A.~J.~Wilkie, \emph{On the decidability of the real exponential field},
in \emph{Kreiseliana}, P.~Odifreddi (ed.), A~K Peters, Wellesley, MA, 1996, 441--467.

\bibitem{Periods}
OpenAI, \href{https://github.com/openai/math/blob/\pin/preprints/Monodromy-and-algebraic-relations-among-periods-December-11-2026/paper.pdf}{\emph{Monodromy and algebraic relations among periods}},
OpenAI Math Release, December 11, 2026 edition. See especially \S\S4--7 and Corollary~7.2.

\bibitem{SC}
OpenAI, \href{https://github.com/openai/math/blob/\pin/preprints/Schanuels-conjecture-December-11-2026/paper.pdf}{\emph{Schanuel's conjecture}},
OpenAI Math Release, December 11, 2026 edition, manuscript dated December 9, 2026. Section and result numbers in this article follow that edition.

\bibitem{Lean}
OpenAI, \href{\repo/lean}{\emph{Mathematics}, Lean sources}, 2026.
\href{\repo}{\texttt{github.com/openai/math}}, revision
\href{\repo}{\texttt{\pin}}.
Paths in the text are relative to \code{lean/OAI/NumberTheory/Transcendence}.

\bibitem{Rib}
P.~Ribenboim, \href{https://doi.org/10.1007/b98892}{\emph{My Numbers, My Friends. Popular Lectures on Number Theory}}, Springer, New York, 2000.

\bibitem{Rosenlicht}
M.~Rosenlicht, \href{https://doi.org/10.2140/pjm.1976.65.485}{\emph{On Liouville's theory of elementary functions}},
Pacific J. Math. \textbf{65} (1976), 485--492.

\bibitem{Roy}
D.~Roy, \href{https://doi.org/10.1007/BF02392486}{\emph{Points whose coordinates are logarithms of algebraic numbers on algebraic varieties}},
Acta Math. \textbf{175} (1995), 49--73.

\bibitem{Vienna}
M.~Waldschmidt, \href{https://webusers.imj-prg.fr/~michel.waldschmidt/articles/pdf/Wien-ESI.pdf}{\emph{Dependence of logarithms on commutative algebraic groups}},
lectures at the Erwin Schr\"odinger Institute, Vienna, October 7, 2003.

\bibitem{Wal}
M.~Waldschmidt, \href{https://doi.org/10.17323/1609-4514-2004-4-1-245-305}{\emph{Open Diophantine problems}},
Mosc. Math. J. \textbf{4} (2004), 245--305. See \S3.1, especially pp.~268--270.

\bibitem{Delhi}
M.~Waldschmidt, \href{https://webusers.imj-prg.fr/~michel.waldschmidt/articles/pdf/LegacyRamanujan2012.pdf}{\emph{From highly composite numbers to transcendental number theory}},
The Legacy of Srinivasa Ramanujan, Delhi, December 2012, slide 66.
\end{thebibliography}
\end{document}